\documentclass[11pt,a4paper]{amsart}
\usepackage[hmargin=26mm,vmargin=21mm,headheight=14pt,headsep=6mm]{geometry}
\usepackage{amsmath,amssymb,mathtools,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Gaussian rotations, Hermite moments and the real Grothendieck constant}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\numberwithin{equation}{section}
\newcommand{\KG}{K_G^{\mathbb R}}
\newcommand{\erf}{\operatorname{erf}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\sg}{\operatorname{sgn}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\D}{\mathcal D}
\newcommand{\esssup}{\operatorname*{ess\,sup}}
\newcommand{\He}{\mathrm{He}}

\title[Gaussian rotations and the Grothendieck constant]{Gaussian rotations, Hermite moments and the real Grothendieck constant}
\date{22 December 2026}
\subjclass[2020]{Primary 46B28, Secondary 60G15, 65G20, 90C27}
\keywords{Grothendieck inequality, Gaussian measure, Hermite projection, cut polytope, moment body, dimension reduction}
\begin{document}
\begin{abstract}
We prove the computer-assisted lower bound $$K_G^{\mathbb R}>1.77343656643021$$ by estimating a Hermite multiplier of degree $21$ on pairs of Gaussian signs. We characterise the closed convex hull of the Gram matrices of the Hermite projections of odd signs by finite systems of sign inequalities. The variables may be divided into any finite number of groups, with a different rotation in each group. We give a dimension estimate uniform in the number of groups and determine the joint moment body of two conditional means. Allowing a transverse rotation to depend on one distinguished coordinate leads to a moment problem with simultaneous quadratic constraints. We solve this problem by weighted projection and determine exactly when constant angles suffice for two transverse degrees. We also show how exchange symmetry affects the gain from inequalities involving the two signs separately.
\end{abstract}
\maketitle

\section{Introduction}

For a real matrix $M=(m_{ij})$ let $S(M)$ and $V(M)$ be the suprema of
\[
  \sum_{i,j}m_{ij}\varepsilon_i\delta_j
  \qquad\text{and}\qquad
  \sum_{i,j}m_{ij}\langle u_i,v_j\rangle,
\]
respectively, where the $\varepsilon_i$ and $\delta_j$ range over the signs $-1,1$ and the $u_i$ and $v_j$ over the unit vectors of a real Hilbert space of arbitrary dimension. The real Grothendieck constant $\KG$ is the least constant $K$ for which $V(M)\le K S(M)$ for all such matrices, of arbitrary size.

We shall be concerned with lower bounds for $\KG$. Our numerical result is the following.

\begin{theorem}\label{main}
We have $\displaystyle \KG> 1.77343656643021$.
\end{theorem}
In the companion paper \cite{Ne} we prove the upper bound $\KG < 1.77959778489$.

At first sight one might expect the proof of Theorem \ref{main} to require the construction of a matrix $M$ for which $V(M)/S(M)$ is large. We shall instead construct an operator $Q$ on Gaussian space. Its norm on scalar signs is small, whereas it fixes every linear function. The coordinates of a high-dimensional Gaussian vector, suitably normalised, then provide an almost optimal test for the vector problem. Lemma~\ref{game} makes this passage from operators to matrices precise.

The starting point is the lower bound $1.773$ of Heilman, Jones and Malavolta \cite[Theorem~4.1 and Appendix~B]{HJM}. They estimate the norm of a Gaussian Hermite multiplier on pairs of signs. Having singled out the direction of the first Hermite projection of the half-sum of the signs, they reduce estimates in arbitrarily many variables to inequalities in one variable. We use fifteen of their quadratic forms, with refinements of the integer estimates due to Uyar \cite{Uyar}. Gu \cite{Gu} obtained the bound $1.77325029862512$ by exploiting further relations between the two signs, and Kawane \cite{Kaw} obtained $1.77325751406846$ using a Gaussian weight. The last two figures are quoted as reported in \cite{table}.

Several steps in this argument involve a loss of information. Write a standard Gaussian vector in the form $(S,Y)$, where $S$ denotes the coordinate in the distinguished direction. Rotating two independent copies of the vector through a common angle gives inequalities for the sums of squares of the Hermite coefficients of each total degree. Once the direction of $S$ has been fixed, however, the degrees in $S$ and $Y$ play quite different r\^oles. By rotating the two groups of coordinates through different angles one obtains inequalities which retain this distinction. Proposition~\ref{strict} shows that even all common rotations together fail to imply certain three-point inequalities of this kind.

This leads to a general question. Which arrays of inner products of Hermite projections of a finite family of signs can occur if we allow mixtures and passage to the limit? Theorem~\ref{rotation} gives a characterisation by finite sign inequalities on products of spheres. Theorem~\ref{finite} gives a quantitative converse for a single finite system. For instance, consider the supremum of the pairing of an odd sign with the image of another odd sign under a Hermite multiplier. If the multiplier has modulus at most one and vanishes above the odd total degree $M$, Corollary~\ref{dimension} bounds the loss in this supremum on restricting each group to $d$ variables by
\[
 e^3(M+2)^2/d .
\]
This estimate is uniform over the multipliers and the number of groups. The main point is to control the contribution of the degrees above $M$ under restriction. Theorem~\ref{mixed} gives a characterisation in terms of mixed coefficients alone. As a consequence we obtain finite linear programmes approximating $1/\KG$, with separate bounds for the errors in degree and dimension (Corollary~\ref{finiteKG}).

The rotation argument has several antecedents. The scalar invariant cut kernel on a sphere occurs in the work of de Oliveira Filho and Vallentin \cite{OV}. Our passage from signs on a sphere to signs on Gaussian space is related to the radial extension in the proof of Naor and Regev \cite{NR}. Normalised Gaussian projections also occur in the dimension reduction theorem of Ghazi, Kamath and Raghavendra \cite{GKR}. Heilman, Jones and Malavolta \cite[Lemma~3.3]{HJM} describe a closure of mixed coefficient sequences by means of asymptotic Gaussian functions, and use common rotations in Appendix~B. Gu's second proof \cite{Gu} uses four-point estimates on intersecting rotation planes. Here we retain the full matrices of inner products at each multidegree and estimate the sum of the trace norm errors through a prescribed degree.

A second loss occurs on completing a square. Let $h=(f+g)/2$ and $k=(f-g)/2$. The terms of degree zero in $Y$ are moments of $\E_Y h(S,Y)$ and $\E_Y k(S,Y)$. The centre of the square obtained by maximising freely in these moments need not be a possible pair of moment vectors. Theorem~\ref{momtheorem} describes their joint range. For fixed first coefficient the improvement is a squared distance to a section of this convex body, as in \eqref{distance}. Theorem~\ref{chord} gives an exact formula for the best estimate obtainable from a common supporting inequality on an interval of first coefficients. In particular two scalar polynomials suffice on each interval. In Section~\ref{bothex} we give an example in which even the full constraint on the first mean is insufficient if the preceding data are held fixed.

There is still information left in the rotation argument. We can keep $S=s$ fixed and rotate the remaining variables through an angle depending on $s$. This gives a family of pointwise quadratic inequalities. Which finite strings of moments have representatives satisfying all these inequalities simultaneously? Theorem~\ref{wmoment} gives an answer in terms of inverse Gram matrices. In Theorem~\ref{classification} we show that, for two distinct positive transverse degrees, constant angles suffice for all weights precisely when the degrees have the same parity and only one moment of each coefficient is retained. The obstruction in Proposition~\ref{frozen} involves degrees $2$ and $6$ of the actual numerical example.

Finally, the two signs may be tested separately. The resulting mixed terms exclude additional moment vectors (Proposition~\ref{array}). Yet Theorem~\ref{exchange} shows that exchanging the signs before completing squares permits us to remove these terms without weakening the resulting upper bound for the Gaussian pairing. The order in which the two operations are performed matters here. In the example of Section~\ref{bothex} the linear term in the moments of $k$ has already been fixed. Exchanging the signs reverses this term and averaging removes it. In the proof of Theorem~\ref{main} we do this before choosing a supporting inequality, so that a single polynomial acting on the mean of $h$ suffices.

The numerical proof can be read independently of several of the structural results. Starting with Lemma~\ref{game}, one needs the Gaussian identity \eqref{mehler} and the inequalities of Section~\ref{twoangles}, the support formula in Section~\ref{body} and the weighted projection of Section~\ref{weightedsec}. Sections~\ref{partition} and~\ref{assemble} combine these estimates into a finite test. The symmetry argument in Section~\ref{sym} explains the simpler form of the test used in Section~\ref{cert} to prove Theorem~\ref{main}. Sections~\ref{comparisons} and~\ref{obstruction} examine how much the successive refinements contribute. Section~\ref{verification} and Appendix~\ref{app} give the details of the verification.

\section{The Gaussian problem}\label{gameSection}

Let $\gamma_n$ be standard Gaussian measure on $\R^n$. A sign function is a measurable function with values in $\{-1,1\}$. Identities between functions, including oddness, are understood almost everywhere. We use the orthonormal Hermite polynomials $\psi_j=\mathrm{He}_j/\sqrt{j!}$, where
\[
 e^{ts-t^2/2}=\sum_{j\ge0}\frac{t^j}{\sqrt{j!}}\psi_j(s).
\]
Products of these polynomials form an orthonormal basis of $L^2(\gamma_n)$. Let $\Pi_m$ be the orthogonal projection onto the span of the basis vectors of total degree $m$. Let $N\ge1$ be an integer. Given $q_1=1$ and $|q_m|\le1$ for $m=3,5,\ldots,2N+1$, put $q_m=0$ at the remaining degrees and set $Q=\sum_m q_m\Pi_m$. The coefficients will be the same in all dimensions. Orthogonal changes of variable preserve each of the spaces onto which $\Pi_m$ projects, since they preserve the spaces of polynomials of degree at most $m$ and at most $m-1$.

\begin{lemma}\label{game}
Suppose that $\langle f,Qg\rangle\le b$ for some $b>0$, all $n\ge1$ and all odd sign functions $f,g$ on $\R^n$. Then $\KG\ge1/b$.
\end{lemma}
\begin{proof}
Given any two sign functions, we may first replace $f$ by the sign of $Qg$ and then $g$ by the sign of the new $Qf$. These replacements can only increase the pairing, by self-adjointness, and both signs can be chosen odd, using the sign of the first coordinate on a zero set.
In fact, denoting the new signs by $f_1,g_1$, we have
\[
 \langle f,Qg\rangle\le\int |Qg|\,\dd\gamma_n
 =\langle Qf_1,g\rangle\le\int |Qf_1|\,\dd\gamma_n=\langle f_1,Qg_1\rangle .
\]
The two functions to which we apply the sign map are odd since the range of $Q$ consists of odd functions.

The vector function $L(X)=X/\sqrt n$ satisfies $QL=L$ and $\|L\|_2=1$. The unit vector function $U(X)=X/\|X\|$ satisfies
\[
 \|U-L\|_2^2=\E(1-\|X\|/\sqrt n)^2\le\E(1-\|X\|^2/n)^2=2/n.
\]
The inequality follows from $|1-r|\le |1-r^2|$ for $r\ge0$. For the last equality use independence and $\Var(X_i^2)=3-1=2$. On vector-valued functions $Q$ acts coordinatewise. Since $(I-Q)L=0$ and $0\le I-Q\le 2I$, we obtain
\[
 0\le 1-\langle U,QU\rangle=\langle U-L,(I-Q)(U-L)\rangle\le 2\|U-L\|_2^2\le 4/n .
\]
To obtain a matrix, fix $n$ and choose a finite measurable partition $(D_i)$ with cells of positive measure. Write $U_i$ for the mean of $U$ on $D_i$ and put $W=\sum_i1_{D_i}U_i$. For the matrix $m_{ij}=\langle1_{D_i},Q1_{D_j}\rangle$ we have
\[
 \sum_{i,j}m_{ij}\varepsilon_i\delta_j
 =\Big\langle\sum_i\varepsilon_i1_{D_i},Q\sum_j\delta_j1_{D_j}\Big\rangle\le b .
\]
As $\|U_i\|\le1$, the vectors
\[
 u_i=(U_i,\sqrt{1-\|U_i\|^2},0),\qquad v_i=(U_i,0,\sqrt{1-\|U_i\|^2})
\]
are unit vectors with $\langle u_i,v_j\rangle=\langle U_i,U_j\rangle$. It follows that
\[
 \langle W,QW\rangle=\sum_{i,j}m_{ij}\langle u_i,v_j\rangle\le V(M)\le\KG b .
\]
Take successively the level sets of simple functions approximating $U$ in $L^2$. The orthogonal projection $W$ onto functions constant on these cells approximates $U$ at least as well. Since $\|Q\|\le1$, replacing $W$ by $U$ in the pairing costs at most $(\|W\|_2+\|U\|_2)\|W-U\|_2$. We conclude that $1-4/n\le\KG b$. Now let $n$ tend to infinity.
\end{proof}

From now on $f,g$ are odd signs. We may assume $n\ge2$ by adjoining an unused coordinate. Put $h=(f+g)/2$ and $k=(f-g)/2$. The pair $(h,k)$ takes its values in $\{(\pm1,0),(0,\pm1)\}$. By rotation invariance we may write $X=(S,Y)$ in such a way that
\[
 \Pi_1 h=aS,\qquad a=\sigma x,\qquad \sigma=\E|S|=\sqrt{2/\pi},\qquad 0\le x\le1.
\]
Indeed, $0\le a=\E Sh\le\sigma$, and for $a=0$ any direction will do. For $d=h,k$ and a multi-index $\nu$ of degree $r=|\nu|$ in the $Y$ variables put
\[
 d_{j,\nu}=\E[d(S,Y)\psi_j(S)\psi_\nu(Y)],\qquad
 y^d_\nu=(d_{2l+p,\nu})_{l=0}^{N},\qquad p=p(r)=1-(r\bmod 2).
\]
Here $\psi_\nu$ is the product polynomial. By oddness only $j+r$ odd need be considered. We have $h_{0,\nu}=0$ if $r=1$, and $(y^h_0)_0=a$. Self-adjointness gives
\begin{equation}\label{energy}
 \langle f,Qg\rangle=\sum_{\nu,j}q_{j+r}(h_{j,\nu}^2-k_{j,\nu}^2).
\end{equation}
All the sums of squares used below converge by Parseval's identity.
Indeed, the cross terms in $\langle h+k,Q(h-k)\rangle$ cancel. The positive and negative squares in \eqref{energy} cannot be chosen independently, since $h^2+k^2=1$ and $hk=0$ pointwise. We next derive constraints on these squares which are independent of the dimension of $Y$.

\section{Anisotropic Gaussian rotations}\label{rot}

We first allow the two groups of variables $S$ and $Y$ to be replaced by any finite number of groups, denoted temporarily by $k$. It is important here to allow several functions and to keep the mixed inner products. For instance, knowing which sequences occur as the energies of $f$ and $g$ separately does not tell us which sequences occur in \eqref{energy}.

\subsection{Finite systems of signs}
Let $X=(X^1,\ldots,X^k)$ consist of independent standard Gaussian vectors, of dimensions $n_1,\ldots,n_k$. For $\alpha\in\mathbb N_0^k$ let $\Pi_\alpha$ be the orthogonal projection corresponding to degree $\alpha_b$ in group $b$ for every $b$. Thus the projection of total degree $m$ is the sum of the $\Pi_\alpha$ with $|\alpha|=m$. Given $s$ odd sign functions $f_1,\ldots,f_s$ of $X$, put
\begin{equation}\label{profile}
 A_\alpha=\big(\langle\Pi_\alpha f_i,\Pi_\alpha f_j\rangle\big)_{i,j=1}^s,\qquad
 C_A(t)=\sum_\alpha t^\alpha A_\alpha,\quad t\in[-1,1]^k .
\end{equation}
Oddness refers to simultaneous reversal of all the variables. Each $A_\alpha$ is positive semidefinite, $A_\alpha=0$ for $|\alpha|$ even, and $\sum_\alpha (A_\alpha)_{ii}=1$. We call arrays with these three properties admissible. In particular $\sum_\alpha\|A_\alpha\|_{\rm tr}=s$, where $\|\cdot\|_{\rm tr}$ denotes the sum of the singular values. The series in \eqref{profile} therefore converges uniformly.

Let $\mathcal A_{k,s}$ be the closed convex hull of the arrays \eqref{profile}, with the dimensions $n_b$ arbitrary, for the norm $\sum_\alpha\|A_\alpha\|_{\rm tr}$. We shall describe this set in terms of finite systems of signs. For a finite set $D$ write
\[
 \operatorname{CUT}(D)=\operatorname{conv}\{\varepsilon\varepsilon^\top:\varepsilon\in\{-1,1\}^D\}.
\]
Thus $P\in\operatorname{CUT}(D)$ if and only if $P$ is the matrix of second moments of a random vector of signs indexed by $D$. Equivalently, for every real symmetric matrix $B$ on $D$ we have $\operatorname{tr}(BP)\le\max_\varepsilon\varepsilon^\top B\varepsilon$, by separation.

For a finite set $E$ of tuples $u=(u^1,\ldots,u^k)$ of unit vectors put
\[
 [u,v]=(\langle u^1,v^1\rangle,\ldots,\langle u^k,v^k\rangle).
\]
In each group the vectors belong to the same Euclidean space, whose dimension may depend on the group. We say that a symmetric matrix-valued function $C$ on $[-1,1]^k$ passes the rotation test on $E$ if
\begin{equation}\label{cut}
 \big(C_{ij}([u,v])\big)_{(u,i),(v,j)\in E\times\{1,\ldots,s\}}
 \in\operatorname{CUT}(E\times\{1,\ldots,s\}).
\end{equation}
For $k=s=1$ the condition on a fixed sphere is the invariant cut kernel condition used in \cite{OV}. Replacing the cut polytope by the cone of positive semidefinite matrices leads to the theory of Schoenberg \cite{Sch} and its extension to products of spheres \cite{GMP}.

\begin{theorem}\label{rotation}
Let $C$ be a continuous function on $[-1,1]^k$ with values in the real symmetric $s$ by $s$ matrices and let $C(-t)=-C(t)$. The following assertions are equivalent.
\begin{enumerate}
\item[\rm (i)] $C=C_A$ for some $A\in\mathcal A_{k,s}$.
\item[\rm (ii)] $C$ passes the rotation test on every finite set $E$ as above.
\end{enumerate}
The array in \textup{(i)} is unique. In \textup{(ii)} it suffices to test one antipodally symmetric $\delta_d$-net of $(\mathbb S^{d-1})^k$ for each of a sequence of dimensions $d\to\infty$, where $\delta_d\to0$. Distances on the product are measured by the maximum of the Euclidean distances in its factors.
\end{theorem}

\begin{proof}
Suppose first that $A$ is given by \eqref{profile}. For each $b$ take independent copies $X_l^b$ of $X^b$, one for each coordinate of $u^b$, independently for different $b$. Then
\[
 X(u)^b=\sum_l u_l^b X_l^b
\]
is standard Gaussian, and the cross covariance of $X(u)^b$ and $X(v)^b$ is $\langle u^b,v^b\rangle I_{n_b}$. For standard Gaussian variables $Z,Z'$ of correlation $t$, the expectation of the product of their Hermite generating functions, with parameters $z,z'$, equals $\exp(tzz')$. Comparing coefficients gives $\E\psi_i(Z)\psi_j(Z')=1_{\{i=j\}}t^i$. Taking products, and then approximating in $L^2$, we obtain
\begin{equation}\label{mehler}
 \E f_i(X(u))f_j(X(v))=(C_A)_{ij}([u,v]).
\end{equation}
For clarity, approximate each function by the sum of its projections of total degree at most $m$. In the product of the two finite sums only equal Hermite multi-indices survive, and their covariance factor is $\prod_b\langle u^b,v^b\rangle^{\alpha_b}$. The error in the expectation is at most the sum of the two $L^2$ approximation errors by Cauchy--Schwarz, since each marginal has the original Gaussian law and both truncated norms are at most one. This argument also covers correlations $1$ and $-1$.
These are the second moments of a single finite system of signs. Convex combinations and passage to the limit preserve \eqref{cut}.

For the converse take a net $E_d$ as in the statement. Choose a random system $(\varepsilon_i(u))_{u,i}$ giving the matrix in \eqref{cut}. Its law has finite support. Writing $\mathbf1=(1,\ldots,1)$, we have $C_{ii}(\mathbf1)=1$ and $C_{ii}(-\mathbf1)=-1$. Consequently $\varepsilon_i(-u)=-\varepsilon_i(u)$ simultaneously for all $u,i$ almost surely.

Let $X$ now consist of $k$ independent standard Gaussian vectors in $\R^d$ and let $U(X)^b=X^b/\|X^b\|$. Choose a nearest point $\widehat U(X)$ of $E_d$ to $U(X)$, measurably and antipodally. For example, on the half where the first nonzero coordinate is positive one takes the first minimiser in a fixed ordering, and on the other half one uses reflection. Null sets on which a denominator vanishes may be ignored. For each outcome of the signs we obtain $s$ odd sign functions
\[
 F_i(X)=\varepsilon_i(\widehat U(X)).
\]
Denote the average of their arrays by $A^{(d)}$. If $Z$ is an independent copy of $X$ and $Y^b=t_bX^b+\sqrt{1-t_b^2}\,Z^b$, \eqref{mehler} and the choice of the signs give
\begin{equation}\label{netidentity}
 C_{A^{(d)}}(t)=\E C([\widehat U(X),\widehat U(Y)]) .
\end{equation}
For each fixed $t$, the inner product in group $b$ before rounding is
\[
 \frac{d^{-1}\sum_{l=1}^d X_l^bY_l^b}
 {(d^{-1}\sum_{l=1}^d(X_l^b)^2)^{1/2}(d^{-1}\sum_{l=1}^d(Y_l^b)^2)^{1/2}} .
\]
The three empirical means converge to $t_b,1,1$, respectively, by the law of large numbers. Rounding alters the inner product by at most $2\delta_d$, by the triangle inequality and the unit norms. Thus the right hand side of \eqref{netidentity} converges to $C(t)$ by boundedness and uniform continuity of $C$, also when $t$ is on the boundary of the cube.

Passing to a subsequence we may suppose that each $A^{(d)}_\alpha$ converges, say to $A_\alpha$. On $\max_b|t_b|\le\rho<1$ the tail of total degree greater than $M$ has trace norm at most $s\rho^{M+1}$. Thus $C(t)=\sum_\alpha t^\alpha A_\alpha$ in the open cube. Taking the trace at $t=\rho\mathbf1$ and letting $\rho\uparrow1$ we find, by monotone convergence,
\[
 \sum_\alpha\operatorname{tr}A_\alpha=\operatorname{tr}C(\mathbf1)=s .
\]
To see why this identity suffices, choose a finite set $F$ of indices with $\sum_{\alpha\in F}\operatorname{tr}A_\alpha>s-\epsilon$. By entrywise convergence the corresponding sum for $A^{(d)}$ eventually exceeds $s-2\epsilon$. Positivity gives
\[
 \sum_{\alpha\notin F}\|A_\alpha^{(d)}-A_\alpha\|_{\rm tr}
 \le\sum_{\alpha\notin F}\operatorname{tr}(A_\alpha^{(d)}+A_\alpha)<3\epsilon .
\]
The sum over $F$ tends to zero by finite dimensionality. Hence $A\in\mathcal A_{k,s}$, and uniqueness follows by differentiating the power series at the origin.
\end{proof}

Theorem~\ref{rotation} describes a closed convex hull. We make no assertion about realisation by a single tuple in prescribed dimensions or with the additional condition $\Pi_1h=aS$. For a linear functional the supremum is unchanged by taking this hull. In particular, with $s=2$, the supremum of $\sum_\alpha q_\alpha(A_\alpha)_{12}$ over the arrays in the theorem is precisely the supremum of the corresponding Gaussian sign pairing over all dimensions, for any bounded family $(q_\alpha)$.

\subsection{How many variables are needed?}
In passing from \eqref{netidentity} to the coefficients one would like to know how much of a very high degree can reappear at low degrees. Mere convergence of the generating functions gives little information on this point. The following estimate requires no assumption on the tail of $A$.

\begin{theorem}\label{finite}
Let $A$ be admissible, let $M\ge1$ be odd and put $m=M+2$. Suppose $d\ge4m^2$ and $0<\delta\le1/(2\sqrt d)$. If $C_A$ passes the test on a single antipodally symmetric $\delta$-net $E$ of $(\mathbb S^{d-1})^k$, there is a finite convex combination $\bar A$ of arrays of odd signs on $(\R^d)^k$ such that
\begin{equation}\label{low}
 \sum_{|\beta|\le M}\|\bar A_\beta-A_\beta\|_{\rm tr}
 \le s\,e^3\,\frac{(M+2)^2}{d}.
\end{equation}
The signs may all be taken constant on the cells of the nearest-point map used in the proof of Theorem~\ref{rotation}.
\end{theorem}

\begin{proof}
We take $\bar A$ to be the average constructed in that proof. For a tuple $u$ of unit vectors let $\Phi_\alpha(u)=\bigotimes_b (u^b)^{\otimes\alpha_b}$, with the zeroth tensor power equal to $1$. Set
\[
 p_{\alpha\beta}=\|\Pi_\beta\Phi_\alpha(\widehat U(X))\|_2^2 .
\]
Here the projection acts on the scalar coordinates of the tensor. Since the tensor has norm one, $\sum_\beta p_{\alpha\beta}=1$. Its inner product with $\Phi_\alpha(\widehat U(Y))$ is $[\widehat U(X),\widehat U(Y)]^\alpha$. Taking expectations in this identity and using \eqref{mehler} on each coordinate gives
\begin{equation}\label{transition}
 \sum_\beta p_{\alpha\beta}t^\beta=\E\big([\widehat U(X),\widehat U(Y)]^\alpha\big),\qquad
 \bar A_\beta=\sum_\alpha p_{\alpha\beta} A_\alpha.
\end{equation}
The second equality follows from \eqref{netidentity} and uniqueness of coefficients, since the iterated series is absolutely convergent in trace norm.

\smallskip\noindent
\emph{Step 1. Retention of the low degrees.}
Consider first a single group without rounding. Write $X=RU$ where $R=\|X\|$ is independent of the direction $U$. For $1\le j\le M$ consider the entries of $U^{\otimes j}$ with all $j$ indices distinct. For each such entry we retain just its coefficient at the corresponding product of $j$ distinct coordinates of $X$. This product is a unit vector of the $j$-th chaos, and the coefficient is
\[
 \E R^j\,\E(U_1^2\cdots U_j^2)=\frac{\E R^j}{\E R^{2j}},
\]
since $\E(X_1^2\cdots X_j^2)=1$. Summing squares over the ordered entries gives the lower bound
\[
 \|\Pi_j U^{\otimes j}\|_2^2
 \ge d(d-1)\cdots(d-j+1)\left(\frac{\E R^j}{\E R^{2j}}\right)^2 .
\]
The density of $R$ is proportional to $r^{d-1}e^{-r^2/2}$ on the positive half-line. Integration by parts gives $\E R^{a+2}=(d+a)\E R^a$ for $a>-d$. By Cauchy--Schwarz applied to $R^{1/2}$ and $R^{3/2}$,
\[
 d^2=(\E R^2)^2\le\E R\,\E R^3=(d+1)(\E R)^2.
\]
Thus $(\E R^j)^2\ge(\E R)^{2j}\ge(d^2/(d+1))^j$ by Jensen's inequality, whereas $\E R^{2j}=\prod_{i=0}^{j-1}(d+2i)$. Substitution gives the lower bound
\[
 \prod_{i=0}^{j-1}\left((1-i/d)(1+2i/d)^{-2}\frac{d}{d+1}\right)
 \ \ge\ 1-\frac{1}{d}\sum_{i=0}^{j-1}(5i+1)
 \ \ge\ 1-\frac{5j^2}{2d}.
\]
Indeed, $1-\prod_i a_i\le\sum_i(1-a_i)$ for $0\le a_i\le1$, by telescoping. The three deficits in the $i$-th factor are bounded by $i/d$, $4i/d$ and $1/d$, respectively, using $1-(1+x)^{-2}\le2x$ for $x\ge0$. The estimate holds also for $j=0$.

For several groups the unrounded projections factorise. Since $\sum_b\alpha_b^2\le|\alpha|^2$, at most $5|\alpha|^2/(2d)$ of the squared norm is outside degree $\alpha$. Moreover,
\[
 \|\Phi_\alpha(U)-\Phi_\alpha(\widehat U)\|^2
 =2-2[U,\widehat U]^\alpha\le|\alpha|\delta^2,
\]
because each inner product is at least $1-\delta^2/2$. Applying the triangle inequality after projection onto the orthogonal complement of degree $\alpha$ we obtain
\begin{equation}\label{retain}
 1-p_{\alpha\alpha}\le
 \left(\sqrt{5/(2d)}\,|\alpha|+\sqrt{|\alpha|}\,\delta\right)^2
 \quad (|\alpha|\le M).
\end{equation}

\smallskip\noindent
\emph{Step 2. Contributions from above the cut-off.}
Let $|\alpha|>M$ be odd, so $|\alpha|\ge m$. In \eqref{transition} put $t=\rho\mathbf1$ with $\rho=m/\sqrt d$. Writing $T_b=\langle\widehat U(X)^b,\widehat U(Y)^b\rangle$, we have
\begin{equation}\label{leak}
 \rho^M\sum_{|\beta|\le M}p_{\alpha\beta}
 \le \E\prod_b |T_b|^{\alpha_b}
 \le \max_b\|T_b\|_{L^m}^m .
\end{equation}
For the last inequality we discard all but $m$ factors of modulus at most one and apply H\"older's inequality. No independence of the rounded directions is needed.

In a single group, with the group index omitted, $\langle U(X),Y\rangle=\rho R+\sqrt{1-\rho^2}\,Z_0$, where $Z_0$ is standard normal and independent of $X$. By Cauchy--Schwarz,
\[
 \|\langle U(X),U(Y)\rangle\|_{L^m}
 \le\|\rho R+\sqrt{1-\rho^2}\,Z_0\|_{L^{2m}}
       (\E\|Y\|^{-2m})^{1/(2m)}
 \le\left(\frac{\rho^2(d+2m)+2m}{d-2m}\right)^{1/2}.
\]
To see the last step, radial integration gives $\E\|Y\|^{-2m}=\prod_{j=1}^m(d-2j)^{-1}$. In the binomial expansion of the other moment the odd terms vanish, $\E R^{2(m-j)}\le(d+2m)^{m-j}$, and
\[
 \binom{2m}{2j}\E Z_0^{2j}
 =\binom mj\prod_{i=0}^{j-1}(2m-2i-1)\le\binom mj(2m)^j .
\]
Consequently the $2m$th moment of the numerator is at most
\[
 \sum_{j=0}^m\binom mj\big(\rho^2(d+2m)\big)^{m-j}(2m)^j
 =\big(\rho^2(d+2m)+2m\big)^m ,
\]
where we used $(1-\rho^2)^j\le1$. The inverse moment is at most $(d-2m)^{-m}$, giving the desired bound after taking $2m$th roots.

Rounding adds at most $2\delta$. Since $d\ge4m^2$ and $m\ge3$, we get
\[
 \frac{\|T_b\|_{L^m}}{\rho}
 \le\frac1m+\left(1+\frac{4m+2d/m}{d-2m}\right)^{1/2}
 \le\frac1m+\sqrt{1+4/m}\le1+3/m.
\]
Here $2\delta/\rho\le1/m$. The inequality $(4m+2d/m)/(d-2m)\le4/m$ is equivalent to $d\ge2m^2+4m$, which follows from $d\ge4m^2$ and $m\ge3$. The last step uses $\sqrt{1+y}\le1+y/2$. Substituting in \eqref{leak} gives
\[
 \sum_{|\beta|\le M}p_{\alpha\beta}
 \le\rho^{m-M}(1+3/m)^m\le e^3\rho^2=e^3m^2/d .
\]

\smallskip\noindent
\emph{Step 3. Summation.}
Put $F=\{\beta:|\beta|\le M\}$. By \eqref{transition} and the triangle inequality, the left-hand side of \eqref{low} is at most
\[
 \sum_{\alpha\in F}\operatorname{tr}A_\alpha
 \Big(1-p_{\alpha\alpha}+\sum_{\beta\in F\setminus\{\alpha\}}p_{\alpha\beta}\Big)
 +\sum_{\alpha\notin F}\operatorname{tr}A_\alpha\sum_{\beta\in F}p_{\alpha\beta}.
\]
As the row sums are one, the bracket is at most $2(1-p_{\alpha\alpha})$. By \eqref{retain} this is bounded by $2(\sqrt{5/2}+1/2)^2M^2/d<e^3m^2/d$. In the second sum only odd $|\alpha|$ contribute and Step~2 gives the same bound. The assertion follows on summing the traces.
\end{proof}

\begin{corollary}\label{dimension}
Let $|q_\alpha|\le1$ and $q_\alpha=0$ for $|\alpha|>M$, with $M$ odd. Write $b_\infty$ for the supremum of $\sum_\alpha q_\alpha\langle\Pi_\alpha f,\Pi_\alpha g\rangle$ over odd signs in arbitrary group dimensions, and $b_d$ for the supremum with each dimension equal to $d$. Then
\[
 0\le b_\infty-b_d\le e^3(M+2)^2/d.
\]
For $d\ge4(M+2)^2$ the same conclusion holds if $b_d$ is replaced by the maximum over odd signs constant on the cells of any one of the nets of Theorem~\ref{finite}.
\end{corollary}
\begin{proof}
For a symmetric two by two matrix $D$ we have $2|D_{12}|\le\|D\|_{\rm tr}$ by testing against the matrix interchanging the two coordinates. Apply \eqref{low} with $s=2$ and observe that an average of pairings is at most the largest of the pairings. For smaller $d$ the asserted estimate follows from $0\le b_d\le b_\infty\le1$.
\end{proof}

\subsection{Mixed coefficients and the Grothendieck constant}
In an application to a bilinear form we may know only the mixed coefficients, without either of the two sequences of energies. It is convenient to have a version of Theorem~\ref{rotation} in which there is no need to find the missing diagonal entries.

\begin{theorem}\label{mixed}
Let $\mathcal B_k$ be the closed convex hull in $\ell^1(\mathbb N_0^k)$ of the arrays $c_\alpha=\langle\Pi_\alpha f,\Pi_\alpha g\rangle$ of two odd signs in arbitrary group dimensions. A continuous odd real function $C$ on $[-1,1]^k$ has the form $\sum_\alpha c_\alpha t^\alpha$ with $c\in\mathcal B_k$ if and only if, for all finite families of tuples of unit vectors $u_i,v_j$ and all real matrices $B=(b_{ij})$ of the corresponding sizes,
\begin{equation}\label{bip}
 \sum_{i,j} b_{ij}C([u_i,v_j])\le S(B).
\end{equation}
\end{theorem}
\begin{proof}
Necessity follows by \eqref{mehler} with different functions on the two sides. Conversely, on an antipodal net take one representative of each antipodal pair and use these representatives on both sides of \eqref{bip}. By separation, the matrix of values is a convex combination of $(\varepsilon_i\delta_j)_{ij}$. Extend the two systems of signs to the opposite representatives by oddness. This gives the required correlations on the entire net, since changing the sign of either tuple changes the sign of $C([u,v])$.

The construction of \eqref{netidentity} gives mixed arrays $c^{(d)}$ with $\sum_\alpha|c^{(d)}_\alpha|\le1$ by Cauchy--Schwarz. As in Theorem~\ref{rotation} we let the dimension tend to infinity and the mesh tend to zero. A coordinatewise limit along a subsequence represents $C$ in the open cube. Call this limit $c$. Since $\sum_\alpha|c_\alpha|\le1$, uniform convergence and continuity give the same representation on the closed cube.

There is a small point here. Equality of the sums of the absolute values need not follow from the value at $\mathbf1$. To prove convergence in $\ell^1$, choose from the outset nets with $\delta_d\le1/(2\sqrt d)$. We can now substitute the series for $C$ in the right-hand side of \eqref{netidentity}, since it is valid also at the boundary. The first identity in \eqref{transition} applies to each monomial separately. As $\sum_{\alpha,\beta}|c_\alpha|p_{\alpha\beta}=\sum_\alpha|c_\alpha|\le1$, we may interchange the sums and compare coefficients. This gives
\[
 c^{(d)}_\beta=\sum_\alpha p_{\alpha\beta}c_\alpha,\qquad
 \|c^{(d)}-c\|_1\le 2\sum_\alpha |c_\alpha|(1-p_{\alpha\alpha}).
\]
Indeed, for each fixed $\alpha$ the $\ell^1$ distance of $(p_{\alpha\beta})_\beta$ from the point mass at $\alpha$ is $(1-p_{\alpha\alpha})+\sum_{\beta\ne\alpha}p_{\alpha\beta}=2(1-p_{\alpha\alpha})$.
For each fixed $\alpha$ in the support of $c$, \eqref{retain} gives $p_{\alpha\alpha}\to1$. Dominated convergence proves the assertion.
\end{proof}

For $k=1$ the greatest $a\ge0$ for which $t\mapsto at$ passes \eqref{bip} is precisely $1/\KG$. Thus the theorem gives a direct description of the mixed coefficient body occurring in \cite[Theorem~2.2]{HJM}. We record also how degree truncation and the dimension estimate give finite approximations to this number. For the Hermite game formulation see Jones and Malavolta \cite{JM} and \cite{HJM}. For a different finite approximation by rational numbers see Zhang and Yang \cite{ZY}.

\begin{corollary}\label{finiteKG}
Let $M$ be odd and $d\ge4(M+2)^2$. Take a net as in Theorem~\ref{finite} for $k=1$. Let $B_{M,d}$ be the minimum, over $q_1=1$, $|q_j|\le1$ for odd $3\le j\le M$, of the maximum of
\[
 \sum_{\substack{1\le j\le M\\j\ {\rm odd}}}q_j\langle\Pi_j f,\Pi_j g\rangle
\]
over pairs of odd signs constant on the cells of the net. For $0<\rho<1$ we have
\begin{equation}\label{approxKG}
 \frac1{\KG}-\frac{e^3(M+2)^2}{d}\le B_{M,d}
 \le\frac1{\rho\KG}+\rho^{M+1}.
\end{equation}
In particular the values of these finite linear programmes tend to $1/\KG$ when $M\to\infty$ and $M^2/d\to0$.
\end{corollary}
\begin{proof}
Let $c_1=1/\KG$ and let $c_m=0$ for $m\ne1$. By Theorem~\ref{mixed} this array belongs to $\mathcal B_1$. For any feasible $q$ the objective evaluated at $c$ is $1/\KG$. The supremum over the original mixed arrays equals that over their closed convex hull, by continuity and linearity. Restricting to the net therefore leaves a maximum of at least $1/\KG-e^3(M+2)^2/d$ by Corollary~\ref{dimension}. The estimate is uniform in $q$, so we may take the minimum.

For the other direction take a nonzero matrix $B$ and unit vectors $u_i,v_j$ attaining $V(B)$. Such vectors exist by compactness, since their span has dimension at most the sum of the two matrix sizes. Put $t_{ij}=\langle u_i,v_j\rangle$ and, for all positive odd $m$,
\[
 q_{m}=\frac{\rho^{m-1}}{V(B)}\sum_{i,j} b_{ij}t_{ij}^{m}.
\]
We have $q_1=1$ and $|q_{m}|\le\rho^{m-1}$ by using tensor powers of the vectors in the definition of $V(B)$. If $C$ represents the mixed coefficients $c$ of any two odd signs, \eqref{bip} gives
\[
 \sum_{m\ {\rm odd}}q_{m}c_{m}
 =\frac{1}{\rho V(B)}\sum_{i,j}b_{ij}C(\rho t_{ij})
 \le\frac{S(B)}{\rho V(B)}.
\]
Indeed $\rho t_{ij}$ is the inner product of the unit vectors $(\rho u_i,\sqrt{1-\rho^2})$ and $(v_j,0)$. Since $\|c\|_1\le1$, omitting the terms from $M+2$ onwards costs at most $\rho^{M+1}$. Taking the infimum over $B$ gives \eqref{approxKG}. For instance, choosing $\rho=(M+1)^{-1/(M+1)}$ gives the asserted convergence. There are finitely many assignments of signs to the cells, so the maximum in the definition of $B_{M,d}$ is the maximum of finitely many linear functions of $q$.
More explicitly, $\E(\sum_{ij}b_{ij}\varepsilon_i\delta_j)^2=\sum_{ij}b_{ij}^2$ for independent uniform signs. Thus $V(B)\ge S(B)>0$ for $B\ne0$, and $\inf_{B\ne0}S(B)/V(B)=1/\KG$ by definition. For the linear programme introduce a variable $z$, require each of the finitely many linear functions to be at most $z$, and minimise $z$ subject to these inequalities and the constraints on $q$.
\end{proof}

The size of the finite programmes in Corollary~\ref{finiteKG} makes this a poor way to compute a sharp bound. We shall use a few of the necessary inequalities in Theorem~\ref{rotation} directly, keeping the distinguished group one-dimensional.

\subsection{Two angles}\label{twoangles}
We return to the two groups of Section~\ref{gameSection}. Let $X'=(S',Y')$ be an independent copy of $X$. For $\alpha,\beta\in[0,\pi/4]$ consider the standard Gaussian vectors
\[
 X_i=(S\cos i\alpha+S'\sin i\alpha,\ Y\cos i\beta+Y'\sin i\beta)
 \quad(i\in\mathbb Z).
\]
For an odd sign function $F$ let $F_{j,\nu}$ denote its Hermite coefficients. From \eqref{mehler} we obtain
\[
 \E[F(X_i)F(X_{i+l})]=\sum_{j,\nu}(\cos l\alpha)^j(\cos l\beta)^r F_{j,\nu}^2.
\]

For three signs $a_0,a_1,a_2$ we have $a_0a_1+a_1a_2-a_0a_2\le1$. If $a_0=-a_2$ the left-hand side is one, and otherwise it is $2a_0a_1-1$. Apply this to $a_i=F(X_i)$. The two adjacent pairs have correlations $(\cos\alpha,\cos\beta)$ and the outer pair has correlations $(\cos 2\alpha,\cos 2\beta)$. Averaging over $F=f,g$ and using $(f_{j,\nu}^2+g_{j,\nu}^2)/2=h_{j,\nu}^2+k_{j,\nu}^2$ gives
\begin{equation}\label{angles}
 \sum_{j,\nu}\Gamma_{j,r}(h_{j,\nu}^2+k_{j,\nu}^2)\le B,
 \qquad
 \Gamma_{j,r}=2u^jv^r-(2u^2-1)^j(2v^2-1)^r,\quad B=1,
\end{equation}
where $u=\cos\alpha$ and $v=\cos\beta$. In particular $\Gamma_{j,r}\ge0$, since $0\le 2u^2-1\le u$ and similarly for $v$. A common angle would give a coefficient depending only on $j+r$. For example, the two coefficients at $(j,r)=(3,0)$ and $(1,2)$ can now be different.

We also use a seven-point inequality of the type considered in \cite{HJM}. With both angles equal to $\pi/7$, oddness gives $a_{i+7}=-a_i$. For such words,
\[
 \sum_{i=0}^6 a_i(a_{i+1}-a_{i+3})\le4.
\]
Indeed, putting $b_i=a_i a_{i+1}$, the $b_i$ are periodic and the sum equals twice the difference between the number of negative triples $b_i b_{i+1}b_{i+2}$ and the number of negative $b_i$. The number of negative $b_i$ is odd, since $\prod_{i=0}^6 b_i=-1$. If there is one, there are three negative triples. If there are three, the number of negative triples is odd and cannot be seven, since then $b_{i+3}=b_i$ for every $i$, forcing all the $b_i$ to coincide. Thus there are at most five. With five or seven negative $b_i$ the bound is immediate. The verifier also checks the $2^7$ words directly. Thus \eqref{angles} holds also with
\[
 \Gamma_{j,r}=\cos^{j+r}(\pi/7)-\cos^{j+r}(3\pi/7),\qquad B=4/7.
\]
Below $(\Gamma,B)$ will denote a nonnegative linear combination of all these pairs.

\begin{proposition}\label{strict}
Already for two groups and one sign there are admissible arrays which pass every test in which the two Gram matrices coincide, but fail a three-point test. The squared first Hermite coefficient in the first group can be prescribed to be any number in $[0,2/\pi)$.
\end{proposition}
\begin{proof}
Let $w_m$ be the energy of degree $m$ of the product of the signs of three independent standard normal variables. By independence and oddness in each variable, $w_m=0$ unless $m\ge3$ is odd, and $\sum_m w_m=1$. Put $A_{1,m-1}=w_m$ for such $m$, with all remaining entries zero. On the diagonal $C_A(t,t)=\sum_m w_mt^m$, which is the correlation function of the product of the three signs. Thus every test with equal Gram matrices is passed.

For the three points in \eqref{angles} take $\alpha=\pi/4$ and $\beta=0$. Each nonzero entry now has coefficient $\sqrt2$, and the left-hand side of the scalar test equals $\sqrt2$. On the other hand the genuine array $A^0$ of $\sg S$ passes this test with equality. Indeed its correlations at angles $\pi/4$ and $\pi/2$ are $1/2$ and $0$, as is seen by measuring the sectors of the plane on which the signs differ. Hence, for $0\le x<1$,
\[
 A^x=x^2 A^0+(1-x^2)A,\qquad
 A^x_{1,0}=\sigma^2x^2,\qquad
 \sum_{j,r}\Gamma_{j,r}A^x_{j,r}=1+(\sqrt2-1)(1-x^2).
\]
The same strict violation persists for nearby angles in the interior, by continuity.
\end{proof}

In this example even the entries with $r=0$ are the squares of the Hermite coefficients of a permissible conditional mean, namely $x\sg S$. The example concerns the logical strength of the two systems of tests. It does not assert optimality of the particular angles used below.

\section{The moment body of the conditional means}\label{body}

In \eqref{energy} the coefficients with $\nu=0$ have a special r\^ole. They occur linearly as well as quadratically in the estimates that we shall use. We determine their possible values before making any estimates.

For $N\ge0$ put $\Psi_N=(\psi_1,\psi_3,\ldots,\psi_{2N+1})^\top$ and let
\[
 \mathcal M_N=\{\E[\Psi_N(S)u(S)]: u\in L^\infty(\gamma_1),\ \|u\|_\infty\le1\}.
\]
Only the odd part of $u$ contributes. This is a finite-dimensional instance of the range of a vector measure, after the change of density $u\mapsto(1+u)/2$. The description by a bounded number of changes of sign is related to the representation theorem for Chebyshev measures \cite{CM}. We give the short argument for the form needed here.

\begin{theorem}\label{momtheorem}
The set $\mathcal M_N$ is a compact, centrally symmetric convex body with support function
\[
 s_N(p)=\E|p^\top\Psi_N(S)|,\qquad p\in\R^{N+1}.
\]
Every boundary point is exposed and is represented, uniquely up to null sets, by the sign of a nonzero odd polynomial of degree at most $2N+1$. Every point of $\mathcal M_N$ is represented by the sign of a nonzero odd polynomial of degree at most $2N+3$.

The set of pairs $(y^h_0,y^k_0)$ of the first $N+1$ odd moments of the two conditional means is, before choosing the orientation of the first axis,
\begin{equation}\label{bodydef}
 \mathcal C_N=\{(v,w):v+w\in\mathcal M_N,\ v-w\in\mathcal M_N\}.
\end{equation}
Its support function is
\begin{equation}\label{joint}
 S_N(p,q)=\tfrac12\big(s_N(p+q)+s_N(p-q)\big)
 =\E\max\{|p^\top\Psi_N(S)|,|q^\top\Psi_N(S)|\}.
\end{equation}
If $\Pi_1h=aS$ is required, with $a\ge0$, the only additional condition on \eqref{bodydef} is $v_0=a$.
\end{theorem}
\begin{proof}
The moment map is weak star continuous on the unit ball of $L^\infty(\gamma_1)$, since each component of $\Psi_N$ belongs to $L^1(\gamma_1)$. This proves compactness, and convexity and symmetry follow from linearity. The support function follows by taking $u=\sg(p^\top\Psi_N)$. For $p\ne0$ this polynomial has a null zero set. Thus the support function is positive away from zero, so the body has nonempty interior. Equality in the support inequality forces $u$ to be the indicated sign almost everywhere. Since every boundary point admits a supporting hyperplane, the assertions about the boundary follow.

The coordinate projection of $\mathcal M_{N+1}$ onto its first $N+1$ entries is $\mathcal M_N$. Above any given point of the latter choose a point with largest last coordinate. It lies on the boundary of $\mathcal M_{N+1}$. Its representing sign has the required degree and changes sign at most $N+1$ times on the positive half-line.
Indeed, an interior point could be moved a little in the direction of the last coordinate. The polynomial representing the lifted point has the form $sP(s^2)$ with $\deg P\le N+1$, which also gives the assertion about changes of sign.

The conditional means of $f=h+k$ and $g=h-k$ are bounded in modulus by one. Their moments are $v+w$ and $v-w$. Conversely, the preceding paragraph supplies two odd signs of $S$ alone with these moments. Their half-sum and half-difference realise $(v,w)$, and the half-sum has first projection $v_0 S$. Maximising
\[
 p^\top v+q^\top w
 =\tfrac12(p+q)^\top(v+w)+\tfrac12(p-q)^\top(v-w)
\]
gives the first identity in \eqref{joint}. The second follows from $(|b+c|+|b-c|)/2=\max\{|b|,|c|\}$ for real $b,c$.
\end{proof}

For example, the face $v_0=\sigma$ consists of just one pair. Indeed, $\E Sh=\E|S|$ implies $h=\sg S$ and hence $k=0$. At an interior value of $v_0$ it can also matter that the two means are considered together. An explicit instance will be given in Section~\ref{bothex}.

\subsection{Polynomial evaluation of the supports}\label{poly}
For a polynomial $P(u)=\sum_{l=0}^N p_lu^l$ put $w_P(s)=sP(s^2/2)$ and $c_j(P)=\E[w_P(S)\psi_{2j+1}(S)]$, $0\le j\le N$. Every linear form on $\mathcal M_N$ occurs in this way, since the $w_P$ run through the odd polynomials of degree at most $2N+1$. In particular
\begin{equation}\label{moment}
 c(P)^\top y^h_0=\E[w_P(S)h(S,Y)]\le s_N(c(P))
 =\sigma\int_0^\infty |P(u)|e^{-u}\dd u=:\mathcal N(P).
\end{equation}
Here we expanded $w_P$ in Hermite polynomials and substituted $u=s^2/2$. For the joint support take arbitrary $P_+,P_-$ and put
\begin{equation}\label{pairpoly}
 p=\tfrac12(c(P_+)+c(P_-)),\qquad q=\tfrac12(c(P_+)-c(P_-)).
\end{equation}
Then $p^\top y^h_0+q^\top y^k_0\le(\mathcal N(P_+)+\mathcal N(P_-))/2$ with the best possible constant. In particular taking $P_+=P_-$ discards all the information about the second mean.

Completing the square gives $\E[S^{2l+1}e^{tS-t^2/2}]=\E(S+t)^{2l+1}$. Comparing coefficients we obtain
\begin{equation}\label{projpoly}
 c_j(P)=\frac{1}{\sqrt{(2j+1)!}}\sum_{l=j}^{N}\frac{(2l+1)!\,p_l}{2^{2l-j}(l-j)!}.
\end{equation}
To check the powers of two, the coefficient of $t^{2j+1}$ in $\E(S+t)^{2l+1}$ for $l\ge j$ is
\[
 \binom{2l+1}{2j+1}\E S^{2(l-j)}
 =\frac{(2l+1)!}{(2j+1)!\,2^{l-j}(l-j)!}.
\]
Multiply by $2^{-l}p_l$ from $w_P$, sum in $l$, and multiply by $\sqrt{(2j+1)!}$ from the generating function.
Let $0=t_0<t_1<\cdots<t_m<t_{m+1}=\infty$ be the endpoints and the distinct positive roots of a nonzero $P$, in order. With $J(\infty)=0$ we have
\begin{equation}\label{integralpoly}
 J(t)=e^{-t}\sum_{l=0}^{N}p_l l!\sum_{i=0}^l\frac{t^i}{i!},
 \qquad \mathcal N(P)=\sigma\sum_{i=0}^m|J(t_i)-J(t_{i+1})|,
\end{equation}
since $J'(t)=-e^{-t}P(t)$. In the computations the roots are known exactly from the factorisation.

For nonnegative $P$ equality holds in \eqref{moment} at $h=\sg S$. This makes squares particularly simple to use. It also indicates their limitation, since all the corresponding hyperplanes pass through the same point. More generally, if $z_i\ge0$, replacing a sum of support inequalities by the inequality for $\sum_i z_iP_i$ costs only $\mathcal N(\sum_i z_iP_i)\le\sum_i z_i\mathcal N(P_i)$. The inequality is strict if two terms of positive weight have opposite signs on a set of positive measure.

\section{One supporting inequality on an interval}\label{interval}

We now come to the question of how to use the moment body. A typical estimate for a sign pairing is a quadratic function of the moments. At a fixed first coefficient we can complete a square in the remaining moments. The centre of this square, however, need not belong to the section of the moment body under consideration. Furthermore, for a finite verification we would like to use the same supporting inequality for a whole interval of first coefficients. Both issues can be treated exactly.

Let $\mathcal C$ be a compact convex subset of $\R\times\R^n$ whose projection on the first coordinate is $[a_-,a_+]$, with $a_-<a_+$. Write
\[
 \mathcal C_a=\{w:(a,w)\in\mathcal C\},\qquad
 s_{\mathcal C}(\lambda,\eta)=\max_{(a,w)\in\mathcal C}(\lambda a+\eta^\top w).
\]
Let $T$ be a positive definite real symmetric matrix and put $\|w\|_T^2=w^\top Tw$. Let $u$ be a polynomial of degree at most two and let $\beta$ be affine with values in $\R^n$. Set
\[
 L(a,w)=u(a)+2\beta(a)^\top w-\|w\|_T^2,\quad
 y(a)=T^{-1}\beta(a),\quad U(a)=u(a)+\|y(a)\|_T^2.
\]
We assume that the coefficient $\kappa$ of $a^2$ in $U$ is nonnegative. At any given $a$ the exact bound is
\begin{equation}\label{distance}
 F(a):=\max_{w\in\mathcal C_a}L(a,w)
 =U(a)-\operatorname{dist}_T(y(a),\mathcal C_a)^2,
\end{equation}
where the distance is taken in the norm $\|\cdot\|_T$. Indeed $L(a,w)=U(a)-\|w-y(a)\|_T^2$.

Let $I=[l,r]\subseteq[a_-,a_+]$ with $l<r$. Adding the nonnegative quantity $s_{\mathcal C}(\lambda,\eta)-\lambda a-\eta^\top w$ to $L$ and maximising freely in $w$ gives the bound
\begin{equation}\label{dualbound}
 D_I(\lambda,\eta)=s_{\mathcal C}(\lambda,\eta)+\tfrac14\|\eta\|_{T^{-1}}^2+
 \max_{a\in\{l,r\}}\big(U(a)-\lambda a-\eta^\top y(a)\big).
\end{equation}
The free maximum is attained at $w=y(a)-\tfrac12T^{-1}\eta$. We need only the two endpoints because the function of $a$ in parentheses is convex. Allowing any finite number of supporting inequalities with nonnegative multipliers cannot improve the infimum of \eqref{dualbound}, by subadditivity and positive homogeneity of $s_{\mathcal C}$.
More explicitly, after adding the supporting inequality the expression to be maximised becomes
\[
 s_{\mathcal C}(\lambda,\eta)+U(a)-\lambda a-\eta^\top y(a)
 +\tfrac14\|\eta\|_{T^{-1}}^2
 -\big\|w-y(a)+\tfrac12T^{-1}\eta\big\|_T^2 .
\]
This explains the occurrence of the quadratic coefficient of $U$ in the following theorem.

\begin{theorem}\label{chord}
Under these assumptions the best upper bound obtained with one supporting inequality on $I$ is
\begin{equation}\label{optdual}
 \min_{\lambda,\eta}D_I(\lambda,\eta)
 =\max_{a\in I}\{F(a)+\kappa(a-l)(r-a)\}.
\end{equation}
In particular the excess over $\max_I F$ is at most $\kappa(r-l)^2/4$. The factor $1/4$ is best possible, even for convex bodies in the plane.
\end{theorem}
\begin{proof}
Let $\widehat U$ be the affine function agreeing with $U$ at $l,r$. Then $\widehat U(a)-U(a)=\kappa(a-l)(r-a)$. Replacing $U$ by $\widehat U$ leaves \eqref{dualbound} unchanged. In particular every $D_I(\lambda,\eta)$ bounds the maximum of the concave function
\[
 G(a,w)=\widehat U(a)-\|w-y(a)\|_T^2
\]
on $\mathcal C\cap(I\times\R^n)$. This maximum is the right-hand side of \eqref{optdual}.

Choose a maximiser $(a_*,w_*)$ and let $(\gamma,\eta)$ be the gradient of $G$ at this point. Differentiating along line segments issuing from $(a_*,w_*)$ gives
\[
 \gamma a+\eta^\top w\le\gamma a_*+\eta^\top w_*=:b
 \quad\big((a,w)\in\mathcal C,\ a\in I\big).
\]
We claim that there is a number $\lambda$ such that
\begin{equation}\label{split}
 s_{\mathcal C}(\lambda,\eta)=\lambda a_*+\eta^\top w_*,
 \qquad (\gamma-\lambda)(a-a_*)\le0\quad(a\in I).
\end{equation}
To verify this directly, separate in the plane the convex sets
\[
 \{(a,\gamma a+\eta^\top w):(a,w)\in\mathcal C\}
 \quad\text{and}\quad I\times(b,\infty).
\]
They are disjoint, and the second has nonempty interior. A nonzero separating functional which is larger on the second set must have nonnegative second coefficient, by unboundedness in the upward direction. This coefficient cannot be zero since the two projections overlap in a nondegenerate interval. After division the functional has the form $(a,z)\mapsto va+z$. The point $(a_*,b)$ belongs to the first set and to the closure of the second, so it lies on the separating line. Taking $\lambda=\gamma+v$ gives precisely \eqref{split}.
In fact, on the first set we obtain $(v+\gamma)a+\eta^\top w\le va_*+b$, with equality at the maximiser. On the closure of the second, taking $z=b$ gives $v(a-a_*)\ge0$. These are the two assertions of \eqref{split}.

Now $\eta=2T(y(a_*)-w_*)$, so equality holds in the free maximisation over $w$ at $a_*$. The slope of the affine function $\widehat U(a)-\lambda a-\eta^\top y(a)$ is $\gamma-\lambda$, since $\gamma=\widehat U'+\eta^\top y'$. By \eqref{split} this affine function attains its maximum on $I$ at $a_*$. The support inequality itself is an equality there. All the upper bounds leading to \eqref{dualbound} are therefore attained for $G$, which proves the identity.

The error bound follows by maximising $(a-l)(r-a)$. For sharpness take $I=[-1,1]$, $T=1$, $y=0$, $u(a)=a^2$ and $\mathcal C=\{(a,w):|a|\le1,\ 1+a^2\le w\le3\}$. Then $F(a)=a^2-(1+a^2)^2$ has maximum $-1$ at $0$, whereas the right-hand side of \eqref{optdual} is zero.
\end{proof}

In fact the constant cannot be improved even if the body and the interval are prescribed, provided that the quadratic functions are allowed to vary. To see this, fix $T$, $\kappa>0$ and $a_0=(l+r)/2$. Choose $w_0\in\mathcal C_{a_0}$ and a vector $e$ with $\|e\|_T=1$. Take
\[
 y_j(a)=w_0+j(a-a_0)e,\qquad
 \beta_j(a)=Ty_j(a),\qquad u_j(a)=\kappa(a-a_0)^2-\|y_j(a)\|_T^2 .
\]
Then $U_j(a)=\kappa(a-a_0)^2$ and $\widehat U_j$ is the constant $\kappa(r-l)^2/4$. The maximum on the right of \eqref{optdual} is this constant, as is seen by taking $a=a_0$. On the other hand $\max_I F_j\to0$. Indeed $F_j(a_0)=0$, and outside any neighbourhood of $a_0$ the distances from $y_j(a)$ to $\mathcal C_a$ tend uniformly to infinity by compactness. Inside $|a-a_0|\le\epsilon$ we have $F_j(a)\le\kappa\epsilon^2$. This applies in particular to the moment bodies of Section~\ref{body}.

\begin{corollary}\label{onepoint}
For a single $a\in[a_-,a_+]$ the infimum of \eqref{dualbound} with $l=r=a$ equals $F(a)$. On a partition of $I$ of mesh $\delta$, the maximum of the best bounds on the subintervals differs from $\max_I F$ by at most $\kappa\delta^2/4$.
\end{corollary}
\begin{proof}
For the first assertion take nondegenerate closed intervals decreasing to $\{a\}$. By compactness the maxima of $L$ on the corresponding parts of $\mathcal C$ decrease to $F(a)$. For any fixed support, its bound at $a$ is at most its bound on each such interval, by convexity. The result follows from Theorem~\ref{chord}, as does the assertion about partitions.
\end{proof}

In the application $\mathcal C$ is $\mathcal C_N$ with the coordinates ordered as $(a,w)=(a,\xi,\zeta)$, where $y^h_0=(a,\xi)$ and $y^k_0=\zeta$. Thus $s_{\mathcal C}(\lambda,\eta)$ is given by \eqref{joint} with $p=(\lambda,\eta_h)$ and $q=\eta_k$, where $\eta=(\eta_h,\eta_k)$. In particular two scalar polynomials suffice on each interval, whatever the degree of the game. The optimality assertion concerns the maximisation over the two means after all other estimates have been chosen. Those estimates may themselves involve losses.

\section{Weighted Hermite moments}\label{weightedsec}

We return to the coordinates of Section~\ref{gameSection}. For almost all $s$ we have
\begin{equation}\label{unit}
 \|h(s,\cdot)\|_2^2+\|k(s,\cdot)\|_2^2=1.
\end{equation}
Keeping only the integral of this identity allows an excess at one value of $s$ to be compensated by a deficit elsewhere. There is a similar loss in the rotation argument. A rotation in the $Y$ variables can be performed for \emph{each fixed} $s$.

Write $\gamma=\gamma_1$. Let $\Pi_r^Y$ denote projection onto the Hermite polynomials of total degree $r$ in $Y$. Put $J=[1/\sqrt 2,1]$ and
\[
  \rho_r(v)=2v^r-(2v^2-1)^r,\qquad v\in J,\quad r\ge0,
\]
where $0^0=1$. Since $0\le 2v^2-1\le v$, $\rho_0(v)=\rho_r(1)=1$ and $0<\rho_r(v)\le 2$. With $F_r(s)=(\Pi_r^Y h(s,\cdot),\Pi_r^Y k(s,\cdot))$ we have
\begin{equation}\label{pointwise}
 \sum_{r\ge0}\rho_r(v)\|F_r(s)\|^2\le1\qquad (v\in J).
\end{equation}

Let $Y'$ be an independent copy of $Y$. Fix $s$ for which $f(s,\cdot)$ is a sign, put $\cos\theta=v$ and let $\varepsilon_i=f(s,Y\cos(i\theta)+Y'\sin(i\theta))$ for $i=0,1,2$. Taking expectations in $\varepsilon_0\varepsilon_1+\varepsilon_1\varepsilon_2-\varepsilon_0\varepsilon_2\le1$ gives, by Mehler's formula,
\begin{equation}\label{single}
 \sum_{r\ge0}\rho_r(v)\|\Pi_r^Y f(s,\cdot)\|_2^2\le1 .
\end{equation}

The corresponding inequality for $g$ holds at the same $s$ outside a null set. Taking the average gives \eqref{pointwise}. The choice $v=1$ gives equality by \eqref{unit}.

\subsection{A moment problem with simultaneous quadratic constraints}

Let $E_r$, $r\ge0$, be real Hilbert spaces, $E=\bigoplus_{r\ge0} E_r$ their Hilbertian direct sum, and $p(r)=(1-r)\bmod 2$, so that $p(r)=1$ for even $r$. Fix $N\ge0$ and put
\[
 \Psi_{N,p}=(\psi_p,\psi_{2+p},\ldots,\psi_{2N+p})^\top,\qquad p=0,1.
\]
Thus $\Psi_{N,1}=\Psi_N$ in the notation of Section~\ref{body}. We consider $F=(F_r)_{r\ge0}\in L^2(\gamma;E)$ with $F_r(-s)=(-1)^{p(r)}F_r(s)$. Its moments are the vectors $z_r=(z_{r,l})_{l=0}^N$ given by
\[
 z_{r,l}=\int_{\R}\psi_{2l+p(r)}(s)F_r(s)\dd\gamma(s).
\]
We write $TF=z$. For a positive even integrable function $w$ bounded away from zero define
\begin{equation}\label{defD}
 G_p(w)=\int_{\R}\frac{\Psi_{N,p}(s)\Psi_{N,p}(s)^\top}{w(s)}\dd\gamma(s),
 \qquad \D_p(w)=G_p(w)^{-1}.
\end{equation}
The inverse exists by linear independence. For an $(N+1)$-square matrix $A$ we use the abbreviation $[A,z_r]=\sum_{i,j=0}^N A_{ij}\langle z_{r,i},z_{r,j}\rangle$.

\begin{lemma}\label{bessel}
For $z_r\in E_r^{N+1}$ we have
\begin{equation}\label{minimum}
 [\D_{p(r)}(w),z_r]
 =\min\left\{\int_{\R}w\|u\|^2\dd\gamma :
 \int_{\R}\Psi_{N,p(r)}u\dd\gamma=z_r\right\}.
\end{equation}
In particular $\D_p(w_1+w_2)\succeq\D_p(w_1)+\D_p(w_2)$ in the ordering of symmetric matrices.
\end{lemma}
\begin{proof}
Write $p=p(r)$ and $b=\D_p(w)z_r$. Put $u_0=w^{-1}\sum_{l=0}^N\psi_{2l+p}b_l$. Its moment vector is $G_p(w)b=z_r$. For any competitor $u$ of finite cost,
\[
 \int w\langle u_0,u\rangle\,\dd\gamma
 =\sum_{l=0}^N\Big\langle b_l,\int\psi_{2l+p}u\,\dd\gamma\Big\rangle
 =\sum_{l=0}^N\langle b_l,z_{r,l}\rangle=[\D_p(w),z_r].
\]
The right-hand side is unchanged if $u$ is replaced by $u_0$. Consequently
\[
 \int w\|u\|^2\,\dd\gamma=[\D_p(w),z_r]+\int w\|u-u_0\|^2\,\dd\gamma .
\]
This proves \eqref{minimum} and uniqueness. Evenness of $w$ gives the asserted parity. Finally, test with scalar moments and minimise the cost for $w_1+w_2$. Each summand is bounded below by the corresponding separate minimum, giving the matrix inequality.
\end{proof}

The following result gives the converse when all weights are allowed. Its point is that the \emph{same} functions $F_r$ must work for all rotations.
\begin{theorem}\label{wmoment}
Suppose $\sum_r\|z_r\|^2<\infty$. Then
\begin{equation}\label{duality}
 \min_{TF=z}\ \esssup_{s\in\R}\ \sup_{v\in J}\sum_{r\ge0}\rho_r(v)\|F_r(s)\|^2
 =\sup_{(w_v)}\ \sum_{r\ge0}[\D_{p(r)}(W_r),z_r],
 \qquad W_r=\sum_v\rho_r(v)w_v .
\end{equation}
On the right we take finite subsets of $J$ containing $1$ and bounded nonnegative even weights $w_v$ with $\sum_v\int w_v\dd\gamma=1$ and $w_1$ bounded away from zero.
\end{theorem}
\begin{proof}
First we exhibit a bounded representative of $z$. For $p=0,1$ put
\[
 H_p=\int_{-1}^1\Psi_{N,p}\Psi_{N,p}^{\top}\,\dd\gamma,\qquad
 F_r(s)=1_{[-1,1]}(s)\sum_{j=0}^N\psi_{2j+p(r)}(s)(H_{p(r)}^{-1}z_r)_j .
\]
A polynomial vanishing almost everywhere on $[-1,1]$ is zero, so both matrices are invertible. Multiplication by $H_{p(r)}$ gives the prescribed moments. Since there are only two matrices and the polynomials are bounded on this interval, $\sup_s\|F_r(s)\|\le C_N\|z_r\|$. Thus the left-hand side is finite. For any representative the series in $v$ converges uniformly wherever $\sum_r\|F_r(s)\|^2<\infty$, since $\rho_r\le2$. The supremum is measurable, being the supremum over a countable dense subset.

For the easy inequality let $F$ be any representative. By Lemma~\ref{bessel} and Tonelli's theorem,
\[
 \sum_r[\D_{p(r)}(W_r),z_r]\le\int\sum_r W_r\|F_r\|^2\,\dd\gamma
 =\sum_v\int w_v\sum_r\rho_r(v)\|F_r\|^2\,\dd\gamma .
\]
The last expression is at most the essential supremum on the left of \eqref{duality}, evaluated at $F$, since the weights have total integral one.

Denote the right hand side by $b$ and fix a finite set $V\subseteq J$ containing $1$. Write $A_v(F)=\sum_r\rho_r(v)\|F_r\|^2$, considered as a function of $s$. In the product of $|V|$ copies of the real space $L^1_{\rm even}(\gamma)$ consider the set
\[
 \mathcal U=\{(u_v)_{v\in V}:\ TF=z,\ A_v(F)\le u_v\ (v\in V)
                \text{ for some }F\text{ of the prescribed parity}\}.
\]
It is convex by convexity of the squared norm. To see that it is closed, let $u^{(i)}\in\mathcal U$ tend to $u$ and take corresponding $F^{(i)}$. Since $\|F^{(i)}\|_2^2\le\int u^{(i)}_1\dd\gamma$, we may pass to a weakly convergent subsequence in $L^2(\gamma;E)$. Its limit $F$ has the required moments and parity. For every measurable set $B$ the map $F\mapsto(1_B\sqrt{\rho_r(v)}F_r)_r$ on $L^2(\gamma;E)$ has norm at most $\sqrt2$. Applying weak lower semicontinuity of the squared norm to its images gives
\[
 \int_B A_v(F)\dd\gamma\le\liminf_i\int_B A_v(F^{(i)})\dd\gamma\le\int_B u_v\dd\gamma.
\]
Hence $u\in\mathcal U$.

If the constant vector $(b)_{v\in V}$ were outside $\mathcal U$, strict separation would give bounded even functions $w_v$ with
\[
 b\sum_v\int w_v\dd\gamma<\inf_{TF=z}\sum_v\int w_v A_v(F)\dd\gamma.
\]
Here $w_v\ge0$, since $\mathcal U$ is closed under addition of nonnegative functions in each component. Adding a positive constant $\delta$ to $w_1$ increases the left hand side by $b\delta$ and cannot decrease the right hand side. For sufficiently small $\delta$ the inequality remains strict. We now normalise the weights to have total integral one. We claim that the infimum of the resulting right hand side is $\sum_r[\D_{p(r)}(W_r),z_r]$.
To see this, let $c>0$ be a lower bound for $w_1$ after normalisation and let $C=2\sum_v\|w_v\|_\infty$. Since $\rho_r(1)=1$, we have $c\le W_r\le C$ for every $r$. If $u_r$ are the individual minimisers in Lemma~\ref{bessel} and $F^0$ is the representative constructed above, then
\[
 c\sum_r\|u_r\|_2^2\le\sum_r\int W_r\|u_r\|^2\,\dd\gamma
 \le C\sum_r\|F^0_r\|_2^2<\infty .
\]
Consequently the individual minima are attained simultaneously, with the required parity. Strict separation would therefore give $b<\sum_r[\D_{p(r)}(W_r),z_r]$, contrary to the definition of $b$.

Finally the closed ball of radius $\sqrt b$ in $L^2(\gamma;E)$ is weakly compact. Within this ball the constraints $TF=z$, the parity requirements and each inequality $A_v(F)\le b$ define weakly closed sets, by the same integral argument. The finite intersection property gives a common representative. A countable dense subset of $J$ and continuity then yield the bound simultaneously for all $v$ outside one null set.
\end{proof}

If the allowed set of angles is reduced to $\{1\}$ the same proof gives a description of a Hilbert space-valued moment body by weighted Bessel inequalities. For the whole of $J$ the theorem describes exactly the relaxation \eqref{pointwise}. A representative furnished by the theorem need not arise from two signs. In particular, the pointwise relations $hk=0$ and $h^2+k^2=1$ on the \emph{product} space are stronger than the constraints used here.

\subsection{Application to the two signs}
We take $E_r$ to be the direct sum of two copies of the $r$-th chaos in $Y$. For the pair $F_r$ in \eqref{pointwise}, the components of $z_r$ in the product Hermite basis are the vectors $y^h_\nu,y^k_\nu$ of Section~\ref{gameSection} with $|\nu|=r$.

\begin{proposition}\label{ctest}
Let $w$ be a positive even integrable function bounded away from zero and let $s\mapsto\mu_s$ be an even measurable family of probability measures on $J$. Then
\begin{equation}\label{testeq}
 \sum_{\nu}\sum_{d=h,k}(y_\nu^d)^\top\D_{p(r)}(W_r)y_\nu^d\le\E w(S),
 \qquad W_r(s)=w(s)\int_J\rho_r(v)\dd\mu_s(v),\quad r=|\nu|.
\end{equation}
In particular we may take $\mu_s=\delta_{v(s)}$ with $v$ even and measurable.
\end{proposition}
\begin{proof}
Integrate \eqref{pointwise} first against $\mu_s$ and then against $w\dd\gamma$. All terms are nonnegative. For each fixed $r$ the minimum of $\rho_r$ on $J$ is positive, so we may apply Lemma~\ref{bessel} to each coefficient. This gives \eqref{testeq}.
\end{proof}

For a fixed $v\in J$ and $\E w(S)=1$, homogeneity of $\D_p$ gives, with $p=p(r)$,
\begin{equation}\label{wtest}
 \sum_\nu\rho_r(v)\big((y^h_\nu)^\top\D_p(w)y^h_\nu+
                      (y^k_\nu)^\top\D_p(w)y^k_\nu\big)\le1 .
\end{equation}

\subsection{Gaussian weights}
For $0\le\theta<1$ put $w_\theta(s)=\sqrt{1-\theta}\exp(\theta s^2/2)$. The matrix in \eqref{wtest} can be calculated without integration. If $B_p$ has rows and columns indexed by $p,p+2,\ldots,p+2N$, set
\begin{equation}\label{gauss}
 (B_p)_{ij}=\sqrt{\frac{i!}{j!}}\,(1+\theta)^{j/2}
 \frac{(\theta/2)^{(i-j)/2}}{((i-j)/2)!}\quad(i\ge j),
 \qquad (B_p)_{ij}=0\quad(i<j).
\end{equation}
Put $a=\sqrt{1+\theta}$. Factoring the generating function as
\[
 e^{tas-t^2/2}=e^{\theta t^2/2}\sum_{j\ge0}\psi_j(s)\frac{(at)^j}{\sqrt{j!}}
\]
shows that the coefficient of $\psi_j(s)$ in $\psi_i(as)$ equals the entry in \eqref{gauss}. Thus $\Psi_{N,p}(as)=B_p\Psi_{N,p}(s)$. Also $\E w_\theta=1$, and
\[
 \frac{\dd\gamma(s)}{w_\theta(s)}
 =\frac{1}{\sqrt{1-\theta^2}}\,\frac{a}{\sqrt{2\pi}}e^{-a^2s^2/2}\dd s .
\]
Substituting $as$ for $s$ in the Gram integral and using orthonormality gives
\begin{equation}\label{gaussD}
  B_p G_p(w_\theta)B_p^\top=(1-\theta^2)^{-1/2}I,\qquad
  \D_p(w_\theta)=\sqrt{1-\theta^2}\,B_p^\top B_p .
\end{equation}
Thus a single weighted test controls entire strings of coefficients of the same parity. In particular the last diagonal entry in the odd block is $\sqrt{1-\theta^2}(1+\theta)^{2N+1}$.

\subsection{What do the rotation tests miss?}
The following example distinguishes a group of dimension one from a group of unrestricted dimension, even if the two conditional means have already been taken into account.

\begin{proposition}\label{wstrict}
There are formal Hermite coefficients satisfying the normalisation $\Pi_1 h=\sigma xS$ with $\sigma=\sqrt{2/\pi}$, the joint moment condition of Theorem~\ref{momtheorem} and all the rotation tests of Theorem~\ref{rotation} for the two groups, for which the left hand side of \eqref{wtest} exceeds $2$ with $N=10$, $v=1$ and $\theta=9/10$.
\end{proposition}
\begin{proof}
Let $a_j=\E[\sg(S)\psi_j(S)]$, $R(t)=\sum_j a_j^2t^j$ and $x=19/20$. Then $R(1)=1$, $a_1=\sigma$, and only odd $j$ occur. We prescribe $k=0$ and take $h_{j,0}=xa_j$. For $r\ge1$ prescribe the squared norms in bidegree $(j,r)$ by
\[
 \sum_{|\nu|=r}h_{j,\nu}^2
  =(1-x^2)[t^j]R(t)^{21}\,[u^r]R(u)^2 ,
\]
where $[t^j]$ denotes extraction of the indicated coefficient. These nonnegative numbers can be assigned to single basis vectors in each bidegree. The support of the new terms has $j\ge21$ odd and $r\ge2$ even. In particular the first projection of $h$ is $\sigma x S$. The prescribed conditional means $x\sg(S)$ and $0$ satisfy the joint moment condition since both their sum and their difference have modulus at most one.

Both formal signs $h\pm k$ have the same coefficients. Every entry of their two by two rotation kernel equals
\[
 x^2 R(t)+(1-x^2)R(t)^{21}R(u)^2 .
\]
The two terms, before multiplication by their respective weights, are the kernels of a half-space and of the product of the signs of $21$ independent coordinates in the first group and two in the second. Both kernels pass every rotation test. Hence so does their convex combination.

For $r\ge2$ the only retained longitudinal degree is $21$. By \eqref{gaussD} these terms alone contribute
\[
 (1-x^2)\sqrt{1-\theta^2}\big((1+\theta)2/\pi\big)^{21}>2 ,
\]
since $[t^{21}]R(t)^{21}=a_1^{42}$ and $\sum_{r\ge2}[u^r]R(u)^2=R(1)^2=1$. For the strict inequality, $\pi<22/7$ and $\sqrt{19}>43/10$ give the lower bound $(39/400)(43/100)(133/110)^{21}>2$.
\end{proof}
The proposition concerns the rotation and mean conditions. It makes no assertion about the fifteen additional one-dimensional inequalities in the numerical proof of Theorem~\ref{main}.

\subsection{Choosing the weights}
There is a way of measuring the loss incurred by using a particular weight in a separation calculation. We give the details since they also suggest a refinement of the numerical search. Fix a finite set $V\subseteq J$, a finite measurable partition into symmetric sets $(B_i)$ of the line with $\mu_i=\gamma(B_i)>0$, and moment data $z_r$, only finitely many of which are nonzero. Put
\[
  W_r=\sum_{v\in V,i}\rho_r(v)t_{vi}1_{B_i},\qquad
  \Phi(t)=\sum_r[\D_{p(r)}(W_r),z_r],
\]
where $t_{vi}\ge0$, $\sum_{v,i}\mu_i t_{vi}=1$ and $\sum_v t_{vi}>0$ for every $i$. Let $u_r$ be the minimiser of \eqref{minimum} for $W_r$ and define
\[
 d_{vi}(t)=\frac{1}{\mu_i}\int_{B_i}\sum_r\rho_r(v)\|u_r(s)\|^2\dd\gamma(s).
\]
Then
\begin{equation}\label{gap}
 \Phi(t)\le\sup_{\widetilde t}\Phi(\widetilde t)\le\max_{v,i}d_{vi}(t).
\end{equation}
Moreover, $t$ attains the supremum if and only if $d_{vi}(t)\le\Phi(t)$ for all $v,i$, with equality whenever $t_{vi}>0$.

Indeed, using the same $u_r$ as competitors at $\widetilde t$ gives
\[
 \Phi(\widetilde t)\le\sum_{v,i}\mu_i\widetilde t_{vi}d_{vi}(t),
 \qquad \Phi(t)=\sum_{v,i}\mu_i t_{vi}d_{vi}(t).
\]
This proves \eqref{gap} and sufficiency. To prove necessity put $t_\epsilon=(1-\epsilon)t+\epsilon\widetilde t$. Applying the first inequality in both directions gives
\[
 \sum_{v,i}\mu_i(\widetilde t_{vi}-t_{vi})d_{vi}(t_\epsilon)
 \le\frac{\Phi(t_\epsilon)-\Phi(t)}{\epsilon}
 \le\sum_{v,i}\mu_i(\widetilde t_{vi}-t_{vi})d_{vi}(t).
\]
Only finitely many $r$ occur. For each of them the values of $W_r$ on the partition stay bounded away from zero as $\epsilon\downarrow0$. The formula in Lemma~\ref{bessel} and continuity of matrix inversion therefore give $d_{vi}(t_\epsilon)\to d_{vi}(t)$. At a maximum the resulting derivative is nonpositive. Taking $\widetilde t$ arbitrarily close to the array with the single entry $\widetilde t_{vi}=1/\mu_i$ yields $d_{vi}(t)\le\Phi(t)$. The weighted average identity forces equality wherever $t_{vi}>0$.

Thus a bin with $d_{vi}(t)>\Phi(t)$ gives a direction of strict improvement for these moment data. The difference on the two sides of \eqref{gap} concerns the separation problem for fixed data. It gives no error estimate for the optimisation over games.

\section{When can the angle be kept fixed?}\label{conditional}

If $\mu_s=\mu$ is independent of $s$, homogeneity of $\D_p$ shows that \eqref{testeq} is the average of the constant-angle tests with the same $w$. When the angle varies, the factor $\rho_r(v(s))$ is placed \emph{inside} the integral defining the inverse matrix. 

Consider one real coefficient in each of two distinct degrees $i,j\ge0$. For an even measurable $v\colon\R\to J$ call $z_i,z_j\in\R^{N+1}$ admissible for $v$ if
\begin{equation}\label{two}
 \sum_{r\in\{i,j\}}z_r^\top\D_{p(r)}(w\rho_r(v(\cdot)))z_r\le\E w(S)
\end{equation}
for every weight $w$ as in Proposition~\ref{ctest}. We can determine exactly when constant angles suffice for this moment problem.

\begin{theorem}\label{classification}
Admissibility for every constant $v$ implies admissibility for every measurable even $v(\cdot)$ if and only if one of the following holds.
\begin{enumerate}
\item[\rm (i)] One of the two degrees is zero.
\item[\rm (ii)] The two degrees have the same parity and $N=0$.
\end{enumerate}
In all other cases there are vectors admissible for every constant $v$ which fail \eqref{two} for an even function taking just two values. Both $w$ and $v$ in this violation may be taken constant on each of finitely many intervals of $|s|$.
\end{theorem}

For example, for degrees $2$ and $6$ the distinction appears as soon as the moments against $\psi_1$ and $\psi_3$ are retained. For degrees $1$ and $2$ the moments against $\psi_0$ and $\psi_1$, respectively, already suffice.

\begin{proof}
Put $\sigma_p=\E |S|^p$ and $\chi_p(s)=(\sg s)^p$ for $p=0,1$, with $\chi_0=1$. If one degree is zero, choose a constant angle maximising $\rho_r$ for the other degree. Since $\rho_0=1$ and \eqref{minimum} is monotone in the weight, this proves (i). For (ii) let $p$ be the common longitudinal parity. Take $w=|s|^p+\delta$ and let $\delta\downarrow0$ in the constant-angle tests. Since $\Psi_{N,p}(s)=s^p$ for $N=0$, dominated convergence gives
\[
 \rho_i(v)z_i^2+\rho_j(v)z_j^2\le\sigma_p^2\qquad(v\in J).
\]
Indeed, the scalar Gram entry $\int |s|^{2p}/(|s|^p+\delta)\,\dd\gamma(s)$ tends to $\sigma_p$ and the mass tends to $\sigma_p$. For $u_r(s)=z_r\chi_p(s)/\sigma_p$ we have $\E S^p u_r(S)=z_r$. Moreover, $\sum_{r\in\{i,j\}}\rho_r(v(s))u_r(s)^2\le1$ pointwise by the displayed inequality. Multiplying by $w$, integrating and applying \eqref{minimum} proves (ii).

Suppose henceforth that the degrees are positive and order them so that $p=p(i)\le q=p(j)$. In the case of equal parities take $i>j$. We assume
\[
 \kappa=2N+q-p>0 .
\]
This is exactly the remaining case. Write $A(t)=\sqrt{\rho_i(t)}$, $B(t)=\sqrt{\rho_j(t)}$ for $t\in J$. We shall prescribe moments having representatives in each ellipse $A(t)^2u_i^2+B(t)^2u_j^2\le1$, with the representatives allowed to depend on $t$.
The difficulty is to arrange that these representatives cannot be chosen simultaneously. We first choose one ellipse on which the representative has equality everywhere. We then vary the representative tangentially to preserve its moments for the other constant angles. Finally we use a linear functional of the prescribed moments to show that switching between two ellipses lowers the available support strictly.

\smallskip\noindent
\emph{Step 1. Choice of a point of contact.}
The maximum of $A$ occurs at a unique $t_0\in J$. For $i\ge2$ it is an interior point with $A''(t_0)<0$ and $B'(t_0)\ne0$. Indeed,
\[
 \rho_r'(t)=2rt^{r-1}\big(1-2t(2t-1/t)^{r-1}\big)\qquad(r\ge1).
\]
For $r\ge2$ the subtracted term increases from $0$ to $2$ with strictly positive derivative in the interior, and the crossing of $1$ is different for distinct $r$ since $0<2t-1/t<1$ there. For $r=1$ the derivative of $\rho_1$ is strictly negative throughout $J$. Thus if $i=1$ we have $t_0=1/\sqrt2$.

For a small $\varepsilon>0$ put
\[
 F(s)=(1+\varepsilon^2|s|^{2\kappa})^{-1/2},\qquad L(s)=\varepsilon |s|^\kappa F(s),
 \qquad M_{p,l}(U)=\E[|S|^{p+2l}U(S)] .
\]
Thus $F^2+L^2=1$. If $i\ge2$, choose $c$ close to $t_0$ such that
\begin{equation}\label{station}
 a_1M_{p,0}(F)+\varepsilon b_1M_{q,N}(L)=0,\qquad
 a_1=\frac{A'(c)}{A(c)},\quad b_1=\frac{B'(c)}{B(c)} .
\end{equation}
At two fixed points on either side of $t_0$, sufficiently close to it, the left hand side has opposite signs for small $\varepsilon$, since $M_{p,0}(F)\to\sigma_p$ and $M_{q,N}(L)=O(\varepsilon)$. We have $c\ne t_0$ since $B'(t_0)\ne0$, and \eqref{station} gives $a_1=O(\varepsilon^2)$ and $c\to t_0$. If $i=1$ we simply take $c=t_0$. All constants below may depend on $i,j,N$.
For $i\ge2$ we may in fact take $|c-t_0|=O(\varepsilon^2)$. The derivative of $A'/A$ at $t_0$ equals $A''(t_0)/A(t_0)<0$, so this follows from the mean value theorem on a sufficiently small fixed neighbourhood. The order $O(\varepsilon)$ for the moments of $L$ follows from $0\le L(s)\le\varepsilon |s|^\kappa$.

Take for $z_i,z_j$ the prescribed Hermite moments of the two functions
\[
 u_i(s)=\chi_p(s)F(s)/A(c),\qquad u_j(s)=\chi_q(s)L(s)/B(c).
\]
Equality holds pointwise in the ellipse at $c$. Multiplication by $\chi_p$ changes the monomial moments of parity $p$ into the functionals $M_{p,l}$. Since the corresponding monomials and Hermite polynomials span the same space, it suffices to preserve these functionals on the even factors, and similarly for $q$.

\smallskip\noindent
\emph{Step 2. Moving along the ellipses when $i\ge2$.}
We seek even functions $X,Y_0,Z$ supported on $[-1,1]$ such that $FX+LY_0=0$ and
\begin{equation}\label{tangent}
 M_{p,l}(X)=a_1 M_{p,l}(F),\quad M_{q,l}(Y_0)=b_1 M_{q,l}(L),\quad
 M_{q,l}(Z)=M_{q,l}(L)\quad(0\le l\le N).
\end{equation}
To this end put $X=-\varepsilon |s|^\kappa Y_0$. Since $p+\kappa=q+2N$, the requirements on $Y_0$ are
\[
 M_{q,l}(Y_0)=b_1 M_{q,l}(L),\qquad
 M_{q,N+l}(Y_0)=-\frac{a_1}{\varepsilon}M_{p,l}(F)\quad(0\le l\le N).
\]
There is just one overlap, at index $N$. The two prescriptions agree precisely by \eqref{station}. All the right hand sides are $O(\varepsilon)$. Use on $[-1,1]$ a polynomial in $s^2$ of degree at most $2N$ and put it equal to zero outside. The Gram matrix of $1,s^2,\ldots,s^{4N}$ for the measure $|s|^q1_{[-1,1]}(s)\dd\gamma(s)$ is positive definite, and its inverse is independent of $\varepsilon$. This gives $\|Y_0\|_\infty=O(\varepsilon)$. The same construction for $Z$ gives $\|Z\|_\infty=O(\varepsilon)$, while $\|X\|_\infty=O(\varepsilon^2)$.

Write $u=t-c$ and put
\[
 d_A=\frac{A(t)}{A(c)}-1-a_1u,\qquad d_B=\frac{B(t)}{B(c)}-1-b_1u,
 \qquad F_t=(1+d_A)F+uX,\quad L_t=L+uY_0+d_B Z .
\]
By \eqref{tangent} we have
\[
 M_{p,l}(F_t)=\frac{A(t)}{A(c)}M_{p,l}(F),\qquad
 M_{q,l}(L_t)=\frac{B(t)}{B(c)}M_{q,l}(L)\qquad(0\le l\le N).
\]
Consequently $\chi_p F_t/A(t)$ and $\chi_q L_t/B(t)$ have the required moments.

We check $F_t^2+L_t^2\le1$ uniformly in $t$. For some $\eta>0$ we have $d_A\le-\eta u^2$. Indeed, the divided difference
\[
 \frac{A(c)+A'(c)(t-c)-A(t)}{(t-c)^2}
\]
extends continuously to $t=c$ with value $-A''(c)/2$. At $c=t_0$ it is strictly positive on all of $J$ by the uniqueness and nondegeneracy of the maximum. Compactness gives a uniform positive lower bound for $c$ close to $t_0$. Also $|d_A|+|d_B|\le C u^2$ by Taylor's theorem, and $1+d_A>0$ since $A$ is bounded away from zero and $a_1=O(\varepsilon^2)$. This proves the assertion outside $[-1,1]$. On this interval $F^2\ge1/2$ and $|L|\le\varepsilon$. Expanding and using $FX+LY_0=0$ gives
\[
 F_t^2+L_t^2-1=(2+d_A)d_A F^2+2ud_A FX+u^2(X^2+Y_0^2)
                 +2d_B Z(L+uY_0)+d_B^2 Z^2 .
\]
The first term on the right is at most $-\eta u^2/2$ and the remaining terms together are $O(\varepsilon^2 u^2)$. This proves the assertion for sufficiently small $\varepsilon$.
For example, the second term is bounded in modulus by $2C|u|^3\|X\|_\infty$, and the terms involving $Z$ by
\[
 2Cu^2\|Z\|_\infty(\varepsilon+|u|\|Y_0\|_\infty)+C^2u^4\|Z\|_\infty^2 .
\]
As $|u|\le1$, these estimates are uniform even as $t$ approaches $c$. Outside the support of the corrections the difference is simply $((1+d_A)^2-1)F^2\le0$.

\smallskip\noindent
\emph{Step 3. The endpoint case $i=1$.}
Here $\rho_1(c)-\rho_1(t)\ge(4c-2)(t-c)$ for $t\in J$. Take $Z$ as in \eqref{tangent}, using only the prescription for $Z$. Put
\[
 F_t=\frac{A(t)}{A(c)}F,\qquad L_t=L+\left(\frac{B(t)}{B(c)}-1\right)Z .
\]
The moment identities of Step 2 still hold. Outside $[-1,1]$ we have $L_t=L$ and $F_t\le F$. On $[-1,1]$ the decrease in $F^2$ is at least $(4c-2)(t-c)/(2A(c)^2)$, whereas $|L_t^2-L^2|\le C\varepsilon^2(t-c)$. We obtain $F_t^2+L_t^2\le1$ also in this case. Thus \eqref{minimum} proves all the constant-angle tests in both cases.

\smallskip\noindent
\emph{Step 4. Two angles suffice.}
Consider the polynomials $P_i(s)=A(c)s^p$ and $P_j(s)=\varepsilon B(c)s^{2N+q}$. Put
\[
 H_t(s)=\left(\frac{P_i(s)^2}{A(t)^2}+\frac{P_j(s)^2}{B(t)^2}\right)^{1/2}.
\]
For \emph{any} representatives $\widetilde u_i,\widetilde u_j$ of our moments,
\[
 \E(P_i\widetilde u_i+P_j\widetilde u_j)
   =\E(P_i u_i+P_j u_j)=\E H_c .
\]
Here the last equality follows from $F+\varepsilon|s|^\kappa L=1/F$ and $p+\kappa=2N+q$.

If $i\ge2$, we have $A(t_0)>A(c)$. Since $\kappa>0$, $H_{t_0}(s)<H_c(s)$ for all sufficiently small nonzero $s$. Take $v(s)=t_0$ on such a neighbourhood of zero and $v(s)=c$ elsewhere. If $i=1$, then $j\ge2$ and we may choose $t_1>c$ with $B(t_1)>B(c)$. Now the term with $P_j$ dominates for large $|s|$. Take $v(s)=t_1$ for $|s|$ sufficiently large and $v(s)=c$ elsewhere. In either case $H(s)=H_{v(s)}(s)$ satisfies $\E H<\E H_c$.

If \eqref{two} held for this $v$, take the minimisers in \eqref{minimum} for the two weights $wA(v(\cdot))^2$ and $wB(v(\cdot))^2$. Cauchy--Schwarz would give
\[
 (\E H_c)^2\le \E w\,\E(H^2/w).
\]
Indeed, take the inner product in $L^2(\gamma;\R^2)$ of
\[
 \sqrt w\,(A(v)\widetilde u_i,B(v)\widetilde u_j)
 \quad\text{and}\quad
 w^{-1/2}(P_i/A(v),P_j/B(v)).
\]
The squared norm of the first vector is the left-hand side of \eqref{two} by minimality, and that of the second is $\E(H^2/w)$.
Taking $w=H+\delta$ and letting $\delta\downarrow0$ gives a contradiction. For a fixed sufficiently small $\delta>0$ the violation is strict. We may approximate $H+\delta$ by step functions of $|s|$ bounded below by $\delta$, converging pointwise almost everywhere and dominated by $C(1+|s|^{2N+1})$. For instance, first truncate the range and then round down $H$ before adding $\delta$. Each of the two branches of $H$ is increasing in $|s|$. Dominated convergence for the masses and Gram matrices, followed by continuity of inversion, proves the last assertion.
\end{proof}

The theorem concerns a projection of the moment conditions. It does not assert that the separating vectors come from signs. Notice that even allowing a different probability distribution of the angle for each weight, independent of $S$, would leave the constant-angle tests unchanged.

\section{Two estimates for a partition}\label{partition}

For $\lambda\ge0$ put $\phi_\lambda(s)=\exp(-\lambda s^2/2)$ and
\[
 p_\lambda(x)=\frac{\erf\sqrt{-(1+\lambda)\log x}}{\sqrt{1+\lambda}}
 \quad(0<x\le1),\qquad p_\lambda(0)=(1+\lambda)^{-1/2}.
\]
Thus $p_\lambda(x)=\E[\phi_\lambda(S)1_{\{|S|\le l\}}]$ for $l=\sqrt{-2\log x}$. Also $\E[|S|1_{\{|S|\le l\}}]=\sigma(1-x)$. For any random variable $0\le W\le1$ with $\E|S|W\le\sigma(1-x)$ it follows that
\begin{equation}\label{bathtub}
 \E[\phi_\lambda(S)W]\le p_\lambda(x).
\end{equation}
Indeed, for $0<x<1$ put $I=1_{\{|S|\le l\}}$ and $c=\phi_\lambda(l)/l$. On $[-l,l]$ we have $\phi_\lambda(S)-c|S|\ge0$ and $W-I\le0$. Both inequalities are reversed off this interval. Hence
\[
 \E[\phi_\lambda(S)(W-I)]\le c\big(\E[|S|W]-\E[|S|I]\big)\le0 .
\]
At $x=0$ use $W\le1$, and at $x=1$ the assumption implies $W=0$ almost surely.

\subsection{Parity}
Let $h_0,h_1$ be the even and odd parts of $h$ with respect to $S$, and use the same notation for $k$. For nonnegative numbers $e_0,\ldots,e_3$ let
\[
 D=\max\big\{0,\ \max_i e_i-e_1,\ \tfrac12\textstyle\sum_i e_i-2e_1\big\}.
\]
We recall the following estimate from \cite{Uyar,Gu}.
\begin{equation}\label{parity}
 e_0\|h_0\|_2^2+e_1\|h_1\|_2^2+e_2\|k_0\|_2^2+e_3\|k_1\|_2^2
 \le e_1+D p_0(x).
\end{equation}
At $(s,Y)$ and $(-s,Y)$ the pair $(h,k)$ takes its values among $(\pm1,0),(0,\pm1)$. If $h$ is nonzero at both points and has opposite signs, then $|h_1|=1$ and the pointwise sum is $e_1$. If $h$ is nonzero at exactly one point, all four absolute values are $1/2$. In this case the sum is $\tfrac14\sum_i e_i\le e_1+D/2$. In the remaining cases $h_1=0$ and the sum is at most $\max_i e_i\le e_1+D$. Thus the pointwise bound in all cases is $e_1+D(1-|h_1|)$. Finally
\[
 \E[|S|(1-|h_1|)]\le\sigma-|\E Sh_1|=\sigma(1-x).
\]
We may therefore apply \eqref{bathtub} with $\lambda=0$ and $W=1-|h_1|$.

\subsection{The weighted estimate}
The next lemma includes the choices $\lambda=0$ of Gu and $\lambda=3/10$ of Kawane. The argument also determines the range of weights for which the coefficient forced by the behaviour at $1$ is admissible.

\begin{lemma}\label{concavity}
For $\lambda\ge0$ put $d_\lambda=(1+4\lambda)/3$. The function
\[
 y\longmapsto p_\lambda(|y|)^2+d_\lambda\sigma^2 y^2
\]
is concave on $[-1,1]$ if and only if $0\le\lambda\le(1+\sqrt{15})/14$. In this range $d_\lambda$ cannot be increased.
\end{lemma}
\begin{proof}
For $0<x<1$ put $l=\sqrt{-2\log x}$ and $u=l^2$. The upper endpoint in $p_\lambda(x)=\sigma\int_0^l e^{-(1+\lambda)s^2/2}\dd s$ has derivative $-1/(xl)$. Using $e^{-(1+\lambda)l^2/2}=x^{1+\lambda}$ and $(1/l)'=1/(xl^3)$ we find
\[
 p_\lambda'(x)=-\frac{\sigma x^\lambda}{l},\qquad
 p_\lambda''(x)=-\sigma x^{\lambda-1}\left(\frac{\lambda}{l}+\frac1{l^3}\right).
\]
In particular $p_0$ is concave. Using $p_\lambda(x)=\sigma l\int_0^1\exp(-(1+\lambda)ut^2/2)\dd t$ we obtain
\[
 -\frac{(p_\lambda^2)''(x)}{2\sigma^2}
 =\frac{e^{-\lambda u}}{u}
 \left((1+\lambda u)\int_0^1 e^{(1+\lambda)u(1-t^2)/2}\dd t-1\right).
\]
The integral has the expansion $\sum_{n\ge0}a_nu^n$, where $a_n=(1+\lambda)^n/(2n+1)!!$. This follows by termwise integration and the recurrence
$\int_0^1(1-t^2)^n\dd t=\frac{2n}{2n+1}\int_0^1(1-t^2)^{n-1}\dd t$.

For $\lambda=0$ the right-hand side is at least $a_1=1/3$. For $\lambda>0$ it equals
\[
 e^{-\lambda u}\sum_{n\ge0} b_n\frac{(\lambda u)^n}{n!},
 \qquad b_n=\frac{n!}{\lambda^n}(a_{n+1}+\lambda a_n).
\]
Here $b_0=d_\lambda$. To determine the sign of the first differences, use $a_{n+1}/a_n=(1+\lambda)/(2n+3)$ twice. This gives
\[
 \frac{b_{n+1}}{b_n}
 =\frac{(n+1)(1+\lambda)(1+(2n+6)\lambda)}
 {\lambda(2n+5)(1+(2n+4)\lambda)} .
\]
Subtracting the denominator from the numerator, we see that $b_{n+1}-b_n$ has the sign of
\[
 2\lambda(1-\lambda)n^2+(1+7\lambda-10\lambda^2)n+1+2\lambda-14\lambda^2.
\]
The constant term is nonnegative precisely for $0\le\lambda\le(1+\sqrt{15})/14$. In this interval $\lambda<1/2$ and $7\lambda-10\lambda^2\ge0$. Thus $b_n\ge b_0$, and the Poisson weights in the preceding expansion sum to one. Outside the interval the expansion at $u=0$ is $b_0+\lambda(b_1-b_0)u+O(u^2)$ with a negative linear coefficient. This proves the claimed range, since concavity on $(0,1)$ is equivalent to $-(p_\lambda^2)''/(2\sigma^2)\ge d_\lambda$. The limit at $u=0$ also shows that $d_\lambda$ cannot be increased. Finally $p_\lambda'(0+)=0$, so the two halves of the even extension meet with derivative zero.
\end{proof}

Set $A(Y)=\E_S[Sh(S,Y)]$ and $U_\lambda(Y)=\E_S[\phi_\lambda(S)k(S,Y)]$. Since $|k|=1-|h|$, at fixed $Y$ we have
\[
 \E_S|S||k(S,Y)|=\sigma-\E_S|S||h(S,Y)|\le\sigma-|A(Y)|.
\]
Thus \eqref{bathtub} gives $|U_\lambda(Y)|\le p_\lambda(|A(Y)|/\sigma)$. In the range of Lemma~\ref{concavity}, Jensen's inequality for $A/\sigma$, of mean $x$, gives
\[
 \E |U_\lambda|^2+d_\lambda \E A^2
 \le \E\big[p_\lambda(|A|/\sigma)^2+d_\lambda A^2\big]
 \le p_\lambda(x)^2+d_\lambda a^2 .
\]
Subtracting $d_\lambda a^2$ we obtain
\begin{equation}\label{heat}
 \|U_\lambda\|_2^2+d_\lambda\Var A\le p_\lambda(x)^2.
\end{equation}
In particular the variance term involves \emph{all} nonconstant Hermite coefficients of $A$.

For any $\lambda$ in Lemma~\ref{concavity} satisfying the concavity condition, the first $N+1$ even Hermite coefficients of $\phi_\lambda$ form the vector $v$ given by
\[
 v_i=\frac1{\sqrt{1+\lambda}}\left(\frac{-\lambda}{1+\lambda}\right)^i
          \frac{\sqrt{\binom{2i}{i}}}{2^i},
 \quad(0\le i\le N),\qquad \tau^2=\frac{1}{\sqrt{1+2\lambda}}-v^\top v .
\]
Indeed, the Gaussian integral of $\phi_\lambda(S)e^{tS-t^2/2}$ equals $(1+\lambda)^{-1/2}\exp(-\lambda t^2/(2(1+\lambda)))$. Thus $\tau^2$ is the squared norm of the remaining coefficients, denoted by $v'$. For $c\ge0$ and $e_2>0$ we have
\begin{equation}\label{tail}
 c(v^\top y+\langle v',w\rangle)^2+e_2\|w\|^2
 \ge c_* (v^\top y)^2,\qquad c_*=\frac{c e_2}{e_2+c\tau^2}.
\end{equation}
The minimum is attained at $w=-c(v^\top y)v'/(e_2+c\tau^2)$. We shall apply this with $y=y^k_\nu$ and $w=(k_{2i,\nu})_{i\ge N+1}$ for odd $r$. The second term on the left uses precisely the corresponding summands in \eqref{parity}.
Indeed, writing $w_0$ for the indicated minimiser and $z=w-w_0$, the left-hand side of \eqref{tail} is exactly
\[
 c_*(v^\top y)^2+e_2\|z\|^2+c\langle v',z\rangle^2.
\]
The mixed term vanishes because $e_2w_0+c(v^\top y+\langle v',w_0\rangle)v'=0$. In particular the part of the parity estimate used in this minimisation must be counted only once.

\section{A finite test for Hermite multipliers}\label{assemble}

We return to the notation of Section~\ref{gameSection}, with $N\ge1$. We spell out how the two preceding methods enter the same quadratic estimate. Their effects are different. Rotations modify the quadratic forms at every transverse degree $r$. A supporting inequality for the means modifies only the constant and linear terms at $r=0$.

\subsection{The one-dimensional input}\label{inputs}
Let $H_0,H_1,K_0,K_1$ be positive semidefinite matrices of order $N+1$, let $\ell_h,\ell_k\in\R^{N+1}$ and $t_0\in\R$. Put $\psi=(\psi_j)_{j=0}^{2N+1}$ and $m_d(Y)=\E_S[\psi(S)d(S,Y)]$ for $d=h,k$, and let $m_{d,p}$ denote the subvector with degrees of parity $p$. We assume that, for some affine function $C$ on the interval under consideration,
\begin{equation}\label{input}
 \E_Y F\le C(x),\qquad
 F=\sum_{p=0}^1(m_{h,p}^\top H_p m_{h,p}+m_{k,p}^\top K_p m_{k,p})
       +t_0 A-2\ell_h^\top m_{h,1}-2\ell_k^\top m_{k,1}.
\end{equation}
Recall that $A(Y)=\E_S[Sh(S,Y)]$. Expanding in the $Y$ variables, we see that \eqref{input} is precisely
\begin{equation}\label{fibre}
 \sum_\nu\big((y^h_\nu)^\top H_p y^h_\nu+(y^k_\nu)^\top K_p y^k_\nu\big)
 +t_0 a-2\ell_h^\top y^h_0-2\ell_k^\top y^k_0\le C(x),
\end{equation}
where $p=p(|\nu|)$. Indeed, the Hermite coefficient of $m_{d,p}$ at $\nu$ is $y^d_\nu$ if $p=p(|\nu|)$ and is zero otherwise. The linear terms retain only the constant coefficient. Nonnegative combinations of estimates of the form \eqref{input} again have this form.

\subsection{The matrices}
Choose $(\Gamma,B)$ as in Section~\ref{rot}, the four weights in \eqref{parity}, with $e_2>0$, and $c\ge0$ for \eqref{heat}. Fix $0\le\lambda\le(1+\sqrt{15})/14$. In the following matrices $p=p(r)$, $j=2l+p$, $0\le l\le N$, and $\eta=(1,0,\ldots,0)^\top\in\R^{N+1}$. Put
\begin{align}
 M^h_r&=H_p+e_p I+\diag_l(\Gamma_{j,r}-q_{j+r})
       +1_{\{r>0,\ r\ {\rm even}\}}\,c d_\lambda\eta\eta^\top,\label{Mh}\\
 M^k_r&=K_p+e_{2+p} I+\diag_l(\Gamma_{j,r}+q_{j+r})
       +1_{\{r\ {\rm odd}\}}\,c_*vv^\top.\label{Mk}
\end{align}
Here $c_*$ is as in \eqref{tail}. In particular we keep $\Gamma_{j,r}$ also when $j+r>2N+1$.

To see how the two rank-one terms arise, expand the functions of $Y$ in \eqref{heat}. Their coefficients at $\nu$ are
\[
 A_\nu=h_{1,\nu},\qquad (U_\lambda)_\nu
 =\sum_{l=0}^N v_l k_{2l,\nu}+\sum_{l>N}v'_l k_{2l,\nu},
\]
where the tail is indexed by its original degrees. The variance removes $\nu=0$ from the sum of squares for $A$. For even $r>0$ the retained contribution is therefore $c d_\lambda(\eta^\top y_\nu^h)^2$. For odd $r$ the terms with $l>N$ in the second formula use $e_2\sum_{l>N}k_{2l,\nu}^2$ in \eqref{tail}, leaving $e_2\|y_\nu^k\|^2$ untouched.
Adding \eqref{fibre}, the rotation inequalities, \eqref{parity} and $c$ times \eqref{heat}, and using \eqref{energy}, we obtain
\begin{align}
 \langle f,Qg\rangle
 &\le B+C(x)+e_1+D p_0(x)+c p_\lambda(x)^2-t_0 a
       +2\ell_h^\top y^h_0+2\ell_k^\top y^k_0 \notag\\
 &\qquad -\sum_\nu\big((y^h_\nu)^\top M^h_r y^h_\nu+(y^k_\nu)^\top M^k_r y^k_\nu\big).
 \label{combined}
\end{align}
In passing to the last line we have used that $A$ is even in $Y$ and $U_\lambda$ is odd, by the oddness of $h,k$ under simultaneous reflection. We have also subtracted the quadratic form of the multiplier from the sum of the quadratic costs. This gives $-q_{j+r}$ in \eqref{Mh} and $+q_{j+r}$ in \eqref{Mk}. The unused terms with $j>2N+1$ can be discarded since $q_{j+r}=0$ and all their remaining weights are nonnegative. For $r>2N+1$ both matrices are automatically positive semidefinite.

\subsection{The two means}
On $[L,R]\subseteq[0,1]$ with $L<R$ choose $0<t<1$. Denoting the affine tangent to a function $w$ at $t$ by $T_t w$, let
\[
 W_0(x)=B+C(x)+e_1+D(T_t p_0)(x)+c(T_t(p_\lambda^2))(x).
\]
Both tangents are upper bounds by Section~\ref{partition}. Write
\[
 M^h_0=\begin{pmatrix}m&\omega^\top\\\omega&H\end{pmatrix},\qquad M^k_0=K,\qquad
 \ell_h=(\alpha_0,\ell_0),\qquad y^h_0=(a,\xi),\quad y^k_0=\zeta.
\]
Suppose $M^h_r,M^k_r$ are positive semidefinite for $1\le r\le 2N+1$, after deleting the first row and column of $M^h_1$. This deletion is permitted since $h_{0,\nu}=0$ for $|\nu|=1$. Then all nonconstant terms in the last sum of \eqref{combined} may be dropped. What remains is exactly $L(a,w)$ of Section~\ref{interval}, with
\begin{equation}\label{dataL}
 \begin{aligned}
 w&=(\xi,\zeta),\qquad T=\diag(H,K),\qquad \beta(a)=(\ell_0-a\omega,\ell_k),\\
 u(a)&=W_0(a/\sigma)+(2\alpha_0-t_0)a-ma^2.
 \end{aligned}
\end{equation}
For $H,K$ positive definite the coefficient of $a^2$ in $U$ is $\kappa=\omega^\top H^{-1}\omega-m$.

To avoid confusing a support direction with the coefficients of the game we write the former as $(P_h,P_k)\in\R^{N+1}\times\R^{N+1}$. Set
\[
 (\alpha,\ell)=\ell_h-\tfrac12 P_h,\qquad
 \ell_*=\ell_k-\tfrac12 P_k,\qquad W=W_0+S_N(P_h,P_k).
\]
\begin{proposition}\label{test}
Under the preceding assumptions, let $H,K$ be positive definite and $\kappa\ge0$. If for $x=L,R$ and $a=\sigma x$ the matrix
\begin{equation}\label{endpoint}
 \begin{pmatrix}
 b-W(x)+(t_0-2\alpha)a+ma^2 &(a\omega-\ell)^\top&-\ell_*^\top\\
 a\omega-\ell&H&0\\
 -\ell_*&0&K
 \end{pmatrix}
\end{equation}
is positive definite, then $\langle f,Qg\rangle\le b-\epsilon$ whenever $L\le x\le R$, for some $\epsilon>0$ independent of the dimension. The least possible maximum of the two endpoint bounds over all support directions is \eqref{optdual} for the data \eqref{dataL} and $I=[\sigma L,\sigma R]$.
\end{proposition}
\begin{proof}
Adding $S_N(P_h,P_k)-P_h^\top y^h_0-P_k^\top y^k_0$ to the right-hand side of the estimate gives the indicated changes of the linear and constant terms. Completing both squares gives the upper bound
\begin{equation}\label{schur}
 W(x)+(2\alpha-t_0)a-ma^2
 +(\ell-a\omega)^\top H^{-1}(\ell-a\omega)+\ell_*^\top K^{-1}\ell_* .
\end{equation}
In detail, put $b_h=\ell-a\omega$ and $b_k=\ell_*$. The expression before free maximisation is \eqref{schur} less
\[
 (\xi-H^{-1}b_h)^\top H(\xi-H^{-1}b_h)
 +(\zeta-K^{-1}b_k)^\top K(\zeta-K^{-1}b_k).
\]
Thus the same two centres occur when one minimises the quadratic form of \eqref{endpoint} with its first coordinate fixed at one.
The Schur complement of $\diag(H,K)$ in \eqref{endpoint} is $b$ minus \eqref{schur}. As a function of $a$, \eqref{schur} has quadratic coefficient $\kappa$, independently of the support. Its maximum is therefore at an endpoint, and the smaller of the two Schur complements serves as $\epsilon$. The last assertion follows from Theorems~\ref{momtheorem} and~\ref{chord}.
\end{proof}

\section{Separate inequalities and exchange symmetry}\label{sym}

For a fixed $\nu$ let $D_+$ and $D_-$ be the matrices obtained by applying Proposition~\ref{ctest} to $f$ and $g$ separately, using \eqref{single} and allowing different weights and angles. With the normalisation of \eqref{testeq} the matrix on $(y_\nu^h,y_\nu^k)$ is then
\begin{equation}\label{crossblock}
 \frac12\begin{pmatrix}D_++D_-&D_+-D_-\\D_+-D_-&D_++D_-\end{pmatrix}.
\end{equation}
The right hand side is the average of the two masses. We first show that the off-diagonal entries can matter.

\begin{proposition}\label{array}
There are formal Hermite coefficients with $\Pi_1 h=0$ which satisfy the joint moment condition for the two means, all the two-group rotation tests of Theorem~\ref{rotation} and \eqref{testeq} for every $N,w,\mu_s$, but violate the inequality with \eqref{crossblock} already for $N=1$ and $v=1$.
\end{proposition}
\begin{proof}
Let $m$ be the median of $|S|$, $V(s)=\sg(|s|-m)$ and $U(Y)=\prod_{i=1}^3\sg(Y_i)$. Take the coefficients of
\[
 h=U/\sqrt2,\qquad k=VU/\sqrt2 .
\]
The two conditional means given $S$ vanish and $\Pi_1h=0$. In each transverse degree the sum of the pointwise squared norms of $h$ and $k$ equals the squared norm for $U$. This gives \eqref{testeq} for all choices of the parameters. Since $\E V=0$, the longitudinal degrees of $h$ and $k$ are disjoint. Thus the two by two rotation kernel of $(h+k,h-k)$ is the arithmetic mean of the kernels of the pairs of signs $(U,U)$ and $(VU,-VU)$. Indeed, in each bidegree the cross terms between $h$ and $k$ vanish. All the indicated rotation tests follow by convexity.

Write $\varphi$ for the standard normal density. In the direction $U$ in the transverse variables, the moments of $h\pm k$ against $1,\psi_2$ are $(1/\sqrt2,\pm a)$, where
\[
 a=\E[\psi_2(S)V(S)]/\sqrt2=2m\varphi(m)>3/8 .
\]
Indeed $\psi_2(s)=(s^2-1)/\sqrt2$ and $(s\varphi(s))'=(1-s^2)\varphi(s)$. By centring and evenness,
\[
 a=\tfrac12\E[(S^2-1)V(S)]=2\int_m^\infty(s^2-1)\varphi(s)\,\dd s=2m\varphi(m).
\]
The median satisfies $\int_0^m\varphi=1/4$. The upper bound $\varphi(s)\le\varphi(0)$ gives $(5/8)\varphi(0)<1/4$, and integrating $\varphi(0)(1-s^2/2)$ to $3/4$ gives $\varphi(0)(3/4-(3/4)^3/6)>1/4$. Hence $5/8<m<3/4$. Also $\varphi(3/4)>3/10$ by the cubic Taylor lower bound for $e^{-9/32}$, giving $a>2(5/8)(3/10)=3/8$.

Take $w_+=(1+9s^2)/10=1+(9\sqrt2/10)\psi_2$ and $w_-=1$. Both have mass one. At $v=1$ all odd transverse degrees use the same even block. Since $\|U\|_2=1$ and $U$ has only odd degrees, we can sum in that direction. For the plus sign the minimum in \eqref{minimum} is at least $(1/\sqrt2+9\sqrt2\,a/10)^2$, by $\E w_+ u^2\ge(\E w_+u)^2$. For the minus sign the minimum equals $1/2+a^2$. Their sum exceeds $2$, as we see by substituting $a=3/8$. This proves the violation.
\end{proof}

\subsection{Which mixed terms survive?}
The exchange $(f,g)\mapsto(g,f)$ fixes $x$ and \eqref{energy}, and acts by $(h,k)\mapsto(h,-k)$. On a fixed interval of $x$ we consider the inputs of Section~\ref{assemble} supplemented by \eqref{testeq} and \eqref{crossblock}. We form upper bounds by adding nonnegative multiples of inequalities, discarding nonpositive transverse quadratic forms, and completing squares in the remaining moments. We allow sums of tests and include the exchanged version of each input inequality. In particular this exchange is made \emph{before} fixing the linear terms of the one-dimensional estimates of Section~\ref{inputs}.

\begin{theorem}\label{exchange}
In this class of estimates the infimum of the upper bounds is unchanged if one uses \eqref{testeq} in place of \eqref{crossblock}, omits the linear term in $k$ from each one-dimensional input, and uses supporting inequalities for the mean of $h$ alone. The conclusion holds pointwise in $x$ and for the endpoint test of Proposition~\ref{test} when the coefficient $m$ there is nonpositive.
\end{theorem}
\begin{proof}
Average the entire estimate with its exchanged version. In \eqref{crossblock} only the two equal diagonal blocks remain. These are obtained by using \eqref{testeq} twice with half the respective multipliers. Each input of Section~\ref{inputs} retains its quadratic terms and its right hand side, and loses the linear term in $k$. The joint support in directions $P_h,P_k$ is
\[
 S_N(P_h,P_k)=\tfrac12\big(s_N(P_h+P_k)+s_N(P_h-P_k)\big),
 \qquad s_N(P)=\E|P^\top\Psi_{N,1}(S)|.
\]
Averaging leaves only the direction $P_h$. Its cost $s_N(P_h)$ is at most $S_N(P_h,P_k)$ by the triangle inequality. Positivity on the transverse subspaces is preserved under conjugation by the change of sign in $k$ and under averaging.

To see precisely what happens when completing squares, write the part to be maximised at a fixed $x$ as
\[
 2u^\top\xi+2v^\top\zeta-
 \begin{pmatrix}\xi\\\zeta\end{pmatrix}^{\!\top}
 \begin{pmatrix}H&C\\ C^\top&K\end{pmatrix}
 \begin{pmatrix}\xi\\\zeta\end{pmatrix},
 \qquad
 \begin{pmatrix}H&C\\ C^\top&K\end{pmatrix}\succ0 .
\]
Here $\xi$ contains the free moments of $h$ and $\zeta$ those of $k$. For fixed $\zeta$ the maximiser is $\xi=H^{-1}(u-C\zeta)$, at which the expression becomes
\[
 u^\top H^{-1}u+2(v-C^\top H^{-1}u)^\top\zeta
 -\zeta^\top(K-C^\top H^{-1}C)\zeta .
\]
The last matrix is positive definite, as is seen by testing the original block matrix on $(-H^{-1}C\zeta,\zeta)$. Completing the remaining square gives the maximum
\[
 u^\top H^{-1}u+
 (v-C^\top H^{-1}u)^\top(K-C^\top H^{-1}C)^{-1}(v-C^\top H^{-1}u).
\]
Averaging sets $v$ and $C$ equal to zero, saving exactly the second term, in addition to any saving in the support. The leading entry $m$ of the $h$ block is unchanged, so $m\le0$ still ensures convexity after completion. Conversely, all the averaged estimates are available in the original class. This proves the equality of the infima.
\end{proof}

The order of these operations matters. In Section~\ref{bothex} we hold the linear term in $k$ fixed and nonzero before choosing a support. The averaging in Theorem~\ref{exchange} changes this term. The theorem would also require modification on a part of a partition defined by a condition on $k$ which is changed by $k\mapsto-k$.

\section{The degree 21 certificate}\label{cert}

We take $N=10$ and $\lambda=3/10$, so $d_\lambda=11/15$. We first specify the one-dimensional estimates, then give the game and its proof. The data and commands for checking all the numerical assertions are included in the ancillary files.

\subsection{The one-dimensional estimates}
We use the rows with indices
\[
 \mathcal I=\{0,1,2,3,4,6,12,15,19,20,23,26,30,32,34\}
\]
from the table of \cite{HJM}. For each row $i$ we are given four positive definite matrices $H_0,H_1,K_0,K_1$ of order $11$, two vectors $\ell_h,\ell_k\in\R^{11}$ and a scalar $t_0$. Let $F_i$ be the corresponding expression in \eqref{input}. The following lemma is proved in the appendix.

\begin{lemma}\label{rows}
With the integers $b_i,U_i,d_i,e_i'$ in the table in Appendix~\ref{app}, for each $i\in\mathcal I$ we have
\[
 \E_Y F_i\le 10^{-15} b_i+10^{-12}\min\{U_i,d_i+e_i'(1-x)\}.
\]
\end{lemma}

For each interval and row we choose the affine bound which is smaller at the tangent point $t$, retaining this choice on the whole interval. Both bounds are valid throughout $[0,1]$. With nonnegative weights $s_i$ we take the sum of the resulting estimates. This specifies $C(x)$ and the matrices, vectors and scalar of \eqref{input}.

We now average each of these estimates with its exchanged version as in Theorem~\ref{exchange}. In \eqref{input} this sets $\ell_k=0$. We also take $P_k=0$ in the supporting inequality for the means.

\subsection{The two weights}
Write $w_G(s)=\sqrt{1-\theta}\exp(\theta s^2/2)$ with $\theta=4/5$, and put $G_p^\circ=\D_p(w_G)$. Let $w$ be an even step function of mass one and $v$ an even step function with values in $J$. We add two instances of \eqref{testeq} with nonnegative multipliers $\beta_G,\beta_S$. More precisely, the changes in the matrices and the scalar of Section~\ref{assemble} are
\begin{equation}\label{add}
 \begin{aligned}
 M_r^d&\longmapsto M_r^d+\beta_G\rho_r(37/40)G_p^\circ+\beta_S\D_p(w\rho_r(v(\cdot)))\qquad(d=h,k),\\
 W_0&\longmapsto W_0+\beta_G+\beta_S .
 \end{aligned}
\end{equation}
Here $p=p(r)$ and $W_0$ denotes the affine scalar in Section~\ref{assemble}. Indeed, we add the two nonnegative differences between the right and left hand sides of \eqref{testeq}, multiplied by the indicated factors. Both masses equal one. No omitted longitudinal coefficients occur in these differences. For $r>21$ the new matrices remain positive semidefinite. At $r=1$ the first row and column of $M_1^h$ are deleted after the additions, since $h_{0,\nu}=0$ for $|\nu|=1$.

Write $a=\sigma x$, $y_0^h=(a,\xi)$ and $y_0^k=\zeta$. Using the modified matrices, put
\[
 M_0^h=\begin{pmatrix}m&\omega^\top\\\omega&H\end{pmatrix},\qquad M_0^k=K,\qquad
 (\alpha,\ell)=\ell_h-\tfrac12 P_h,\qquad W=W_0+s_N(P_h).
\]
Once the transverse matrices are positive semidefinite on the indicated subspaces, the remaining upper bound for \eqref{energy} is
\begin{equation}\label{uncompleted}
 W(x)+(2\alpha-t_0)a-ma^2+2(\ell-a\omega)^\top\xi-\xi^\top H\xi-\zeta^\top K\zeta .
\end{equation}
Here $t_0$ is the coefficient of $A$ in \eqref{input}. For $H,K$ positive definite the maximum of \eqref{uncompleted} over $\xi,\zeta$ is
\begin{equation}\label{usym}
 U(x)=W(x)+(2\alpha-t_0)a-ma^2+(\ell-a\omega)^\top H^{-1}(\ell-a\omega).
\end{equation}
Since $a=\sigma x$ and $W$ is affine on the interval, the coefficient of $x^2$ in $U$ is $\sigma^2(\omega^\top H^{-1}\omega-m)$. If $m\le0$ this is nonnegative, so it suffices to evaluate $U$ at the two endpoints.

\subsection{Proof of Theorem~\ref{main}}
We use the same game on every interval. The numerators are given below with denominator $10^{12}$.
\begin{center}
\begin{tabular}{rr@{\hspace{12mm}}rr@{\hspace{12mm}}rr}
\toprule
$m$&$10^{12}q_m$&$m$&$10^{12}q_m$&$m$&$10^{12}q_m$\\
\midrule
1&$1000000000000$&9&$84854149380$&17&$-66426747355$\\
3&$-668321855525$&11&$74726023105$&19&$-30633394880$\\
5&$-130879374463$&13&$73445614023$&21&$15122551132$\\
7&$54021774106$&15&$-10966528105$&&\\
\bottomrule
\end{tabular}
\end{center}
The file \texttt{conditional.json} specifies $109$ consecutive closed intervals covering $[0,1]$, $60$ pairs of cosines for the two-angle inequalities of Section~\ref{twoangles}, and the multipliers of these inequalities and the seven-point inequality. For each interval in $x$ the two step functions are specified on the $241$ sets
\[
 j/20\le |s|<(j+1)/20\quad(0\le j<240),\qquad |s|\ge12 .
\]
The step function with the prescribed positive integer heights is divided by its Gaussian integral to obtain $w$. The cosines $v$ have denominator $10^{12}$. The normalisation of $w$ takes place before multiplication by $\rho_r(v)$.

It is useful to observe that the estimate \eqref{heat} has two opposing effects. Its contribution to $W_0$ increases the bound, whereas its contributions to the transverse matrices help to make them positive. Thus, if the latter matrices remain positive semidefinite on setting $c=0$, we may dispense with this estimate on the interval in question. On interval $69$ we have done so.

For each of the $109$ intervals there are two transverse forms for each of the $21$ degrees $r=1,\ldots,21$. Thus there are $109\cdot42=4578$ such tests. In degree zero we test $K$ once and the matrix obtained by adjoining the constant coordinate to $H$ twice, once at each endpoint. Even at an endpoint shared by two intervals these tests have to be made separately, since the multipliers can change.
The finite checks of Section~\ref{verification} give positive definiteness of all $4578$ transverse matrices on the required subspaces, of all $109$ matrices $K$, and of the $218$ endpoint matrices $V$ of Section~\ref{endcheck} at the auxiliary value $0.5639$. In particular $H$ is positive definite. Throughout we have $m<-0.408$. The largest endpoint value $U_*$ of \eqref{usym} occurs at the left endpoint $x=0.944305177256$ of interval $69$ and satisfies
\[
 0.56387694881747099061445 < U_* < 0.56387694881747099061446 .
\]
Every $x\in[0,1]$ belongs to at least one of the intervals, and each associated quadratic $U$ is convex. Hence $\langle f,Qg\rangle\le U_*$ in every dimension. In particular $U_*<b:=563876948817471/10^{15}$. The difference between $b$ and the upper endpoint just displayed is $9.38554\cdot10^{-18}$. Applying Lemma~\ref{game} with $U_*$ gives $\KG\ge1/U_*>1/b$. For the final rounding, $563876948817471\cdot177343656643021<10^{29}$. This proves Theorem~\ref{main}.\qed

\section{Comparison of the estimates}\label{comparisons}
All entries in the last column are strict lower bounds, rounded down. The second column counts pairs of cosines for the ordinary two-angle inequalities of Section~\ref{twoangles}. The third column counts intervals in $x$.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Estimate & Angle pairs & Intervals & Lower bound\\
\midrule
Joint support without weights & 14 & 39 & $1.77338324163788$\\
Original game with $w_{9/10}$ &14 &39&$1.77338723817470$\\
Three Gaussian weights &22&79&$1.77341235290527$\\
Nine step weights used separately &37&109&$1.77342760247682$\\
One combined step weight &37&109&$1.77342788499241$\\
After exchange averaging &37&109&$1.77342788824848$\\
Conditional angles (Theorem~\ref{main}) &60&109&$1.77343656643021$\\
\bottomrule
\end{tabular}
\end{center}
In the second line the game, angle pairs and subdivision are unchanged, $v=1$ in \eqref{wtest}, and the multipliers have been chosen afresh. In the third line the Gaussian parameters are $7/10,4/5,9/10$, and $v=37/40$. Both the game and the subdivision have changed. The table gives feasible values. No optimality of the searches is asserted.

The fourth and fifth lines allow a more precise comparison. The Gaussian term with $\theta=4/5$ is common to both. On each interval the fourth calculation uses nine step functions $w_i$ with coefficients $\beta_i$ at the same $v$. With $\beta=\sum_i\beta_i>0$ and $w=\beta^{-1}\sum_i\beta_i w_i$, Lemma~\ref{bessel} gives
\[
  \beta\D_p(w)\succeq\sum_i\beta_i\D_p(w_i).
\]
The contribution to $W_0$ is $\beta$ in both cases. Thus combining the weights before projecting can only strengthen the estimate. For the fifth line we formed $w$ numerically, rounded its computed values to multiples of $10^{-15}$ and normalised again. We checked these weights directly. All the other data, including the supporting polynomials, agree in these two lines. The gain persists after rounding.

In the sixth line we average the estimates of the fifth line under exchange. We keep the game, all multipliers and even the costs of the joint supports. This amounts to using two supporting inequalities for $h$ with half the respective multipliers. The comparison therefore involves no new optimisation. The maximum occurs at the left endpoint $x=0.920121918161$ of interval $42$ and lies between $0.56387970812145369606465$ and $0.56387970812145369606466$. In the last line the game, grid, weights and other multipliers have also changed. We isolate the effect of the conditional angles in Section~\ref{obstruction}.

\subsection{What is gained by keeping both means?}\label{bothex}
We return to the first line of the table, before exchange averaging, to explain a feature of Theorem~\ref{momtheorem}. The associated game, specified in \texttt{joint.json}, has the following numerators with denominator $10^{12}$.
\begin{center}
\begin{tabular}{cr@{\qquad\qquad}cr}
\toprule
$m$ & $10^{12}q_m$ & $m$ & $10^{12}q_m$\\
\midrule
1 & $1000000000000$ & 13 & $71576058708$\\
3 & $-662538224430$ & 15 & $-8195211536$\\
5 & $-143235546599$ & 17 & $-58644254791$\\
7 & $51094138038$ & 19 & $-40183898070$\\
9 & $85134495473$ & 21 & $17460021591$\\
11 & $76244537484$ &&\\
\bottomrule
\end{tabular}
\end{center}

The file \texttt{joint.json} specifies $39$ consecutive closed intervals covering $[0,1]$. Each interval has its own multipliers, tangent point and pair of polynomials $P_+,P_-$. The coefficients $q_j$ are the same throughout. In Proposition~\ref{test} we take
\[
 (P_h,P_k)=\big(\tfrac12(c(P_+)+c(P_-)),\tfrac12(c(P_+)-c(P_-))\big).
\]
Thus $W-W_0=(\mathcal N(P_+)+\mathcal N(P_-))/2$ by \eqref{joint}. The following are the finite checks used in the proof.
\begin{enumerate}
\item All multipliers of the one-dimensional, rotation, parity and weighted estimates are nonnegative, $e_2>0$ and $0<t<1$. The fourteen pairs of cosines lie in $[1/\sqrt2,1]^2$. All $78$ polynomial products have degree ten and the normalisations of Section~\ref{dataconv} are well defined.
\item On each interval the $42$ matrices in Proposition~\ref{test} for $r\ge1$, after the specified deletion, are positive definite. The maximum of $m=(M^h_0)_{00}$ is less than $-0.37599$. The matrices $H,K$ are positive definite, so $\kappa>0$.
\item The largest of the $78$ values of \eqref{schur} occurs at the right endpoint $x=0.942008019140$ of interval $27$. It lies strictly between
\begin{equation}\label{numb}
 0.563893904329674\quad\text{and}\quad 0.563893904329675.
\end{equation}
\end{enumerate}
It follows from Proposition~\ref{test} that there is a uniform upper bound for $\langle f,Qg\rangle$ strictly less than the second number in \eqref{numb}. Lemma~\ref{game} gives $\KG>1.77338324163788$ for this comparison.

The file \texttt{game.json} uses the same $q_j$, angles, row weights, rotation weights, parity weights, heat multipliers and tangent points, in the same order. It uses a different subdivision and fourteen polynomials acting only on $y^h_0$. The largest value of \eqref{schur}, with the separate costs added, lies between $0.563893998264273$ and $0.563893998264274$. One can already improve some individual bounds without changing the linear terms. For instance, on the third interval the second and sixth weighted polynomials have opposite signs at $u=1/4$, as follows directly from their factors and \eqref{projpoly}. Combining them before computing the cost gives a strict saving by \eqref{moment}.

A comparison between two lists of multipliers says little about what a different choice of polynomials might achieve. The following example permits a stronger conclusion. On interval $28$ of \texttt{joint.json} keep \emph{all} the data preceding the use of the moment body fixed. Its endpoints are $0.942008019140$ and $0.943090058136$. Even imposing the entire constraint $(a,\xi)\in\mathcal M_{10}$, while leaving $\zeta$ free, the supremum of $L$ in \eqref{dataL} exceeds $0.563893930$. This is larger than the upper endpoint of \eqref{numb}.

Indeed, put
\[
 (t_1,t_2,t_3,t_4)=10^{-6}(24132,50302,653298,660587),\qquad
 v(s)=\sg\left(s\prod_{i=1}^4(s^2/2-t_i)\right).
\]
Take $(a,\xi)=\E[\Psi_{10}(S)v(S)]$ and
\[
 \zeta=10^{-5}(705,-6595,1033,-1214,835,-523,262,-21,-579,563,-456)^\top.
\]
To evaluate the moments let $\varphi$ be the standard normal density. Integrating $(\varphi\psi_{2j})'=-\sqrt{2j+1}\,\varphi\psi_{2j+1}$ between successive changes of sign gives
\[
 \E[\psi_{2j+1}(S)v(S)]
 =\frac{\sigma}{\sqrt{2j+1}}\left(\psi_{2j}(0)+
 2\sum_{i=1}^4(-1)^i e^{-t_i}\psi_{2j}(\sqrt{2t_i})\right).
\]
In fact the polynomial has positive sign on $(0,\sqrt{2t_1})$. The contributions at each of the four positive zeros occur twice, with the same sign, since both the orientation of the integration endpoint and the sign of the polynomial change. Reflection doubles the integral on the positive half-line. At $j=0$ the displayed formula reduces to $a/\sigma=1+2\sum_{i=1}^4(-1)^i e^{-t_i}$.
Substitution in \eqref{dataL} gives $0.94201294<a/\sigma<0.94201296$ and $L(a,(\xi,\zeta))>0.5638939300579$. These strict inequalities are checked by \texttt{exact\_game.py}. Thus even a separate choice of a supporting inequality for the first mean at \emph{each} $a$ would be insufficient with these data. The example is a point in the relaxation. We make no claim that the two vectors are jointly realisable by signs, or that other choices of the preceding estimates would encounter the same obstruction.

\section{Limitations of the estimates}\label{obstruction}

\subsection{The cost of using constant angles}
On interval $27$ keep the game, the two weights $w_G,w$ and all the data preceding \eqref{add} fixed, including the direction and cost of the supporting inequality. Replace the two matrix additions in \eqref{add} by
\begin{equation}\label{replacement}
 \beta'_G G_p^\circ\int_J \rho_r\dd\mu_G+\beta'_S\D_p(w)\int_J \rho_r\dd\mu_S ,
\end{equation}
where $\beta'_G,\beta'_S\ge0$ and $\mu_G,\mu_S$ are arbitrary probability measures on $J$. The scalar addition becomes $\beta'_G+\beta'_S$. Thus arbitrarily many constant-angle tests with either of these weights may be used. The two distributions may differ, but each must be independent of $S$ and common to all transverse degrees.

\begin{proposition}\label{frozen}
If the transverse matrices for \eqref{replacement} are positive semidefinite on the required subspaces, the supremum of \eqref{uncompleted} over the free moments at the left endpoint of interval $27$ exceeds $0.563877696563$. In particular this form of the endpoint argument misses $b$ by more than $7.47\cdot10^{-7}$.
\end{proposition}
\begin{proof}
Put $G=G_1^\circ$, $D=\D_1(w)$ and let $A_2=M_2^k$, $A_6=M_6^h$ \emph{before} either addition in \eqref{add}. For nonzero vectors $Y_2,Y_6\in\R^{11}$ and $c_2=3$, $c_6=1$ put
\[
 R=-\sum_{r=2,6}c_r\frac{Y_r^\top A_r Y_r}{Y_r^\top D Y_r},
 \qquad C=\sum_{r=2,6}c_r\frac{Y_r^\top GY_r}{Y_r^\top D Y_r}.
\]
For each $r=2,6$, positivity after the two additions requires
\[
 -\frac{Y_r^\top A_rY_r}{Y_r^\top DY_r}
 \le\beta'_G\frac{Y_r^\top GY_r}{Y_r^\top DY_r}\int_J\rho_r\,\dd\mu_G+
 \beta'_S\int_J\rho_r\,\dd\mu_S .
\]
Multiply the first inequality by three and add the second. It is essential that one and the same $\mu_S$ occurs in both terms.
Testing the two matrices on these vectors and using $\rho_r\le2$ gives
\begin{equation}\label{necessary}
 R\le 2C\beta'_G+\beta'_S\int_J(3\rho_2+\rho_6)\dd\mu_S
 \le 2C\beta'_G+4.741\beta'_S .
\end{equation}
Indeed, writing $t=v^2$, the integrand is $P(t)=3(2t-(2t-1)^2)+2t^3-(2t-1)^6$. On $[1/2,1]$ we have $P''(t)=-24+12t-120(2t-1)^4\le-12$. At $t=17/20$ the value and derivative are $4.740601$ and $-0.08184$, respectively. The maximum is therefore at most $4.740601+0.08184^2/24=4.7408800744$.
Indeed, the bound on $P''$ gives $P(17/20+h)\le4.740601-0.08184h-6h^2$. The quadratic on the right attains its maximum at $h=-0.08184/12$.

At $x=0.889650313722$ set $y=(\sigma x,\xi)$ and take $\zeta=0$. Denote by $U_0(y)$ the value of \eqref{uncompleted} with both multipliers zero. Since $\rho_0=1$, its value after \eqref{replacement} is
\[
 U_0(y)+d_G\beta'_G+d_S\beta'_S,\qquad d_G=1-y^\top Gy,\quad d_S=1-y^\top Dy .
\]
If $4.741d_G>2C d_S>0$, then \eqref{necessary} gives the lower bound
\begin{equation}\label{forced}
 U_0(y)+d_G\beta'_G+d_S\beta'_S\ \ge\ U_0(y)+d_S R/4.741 .
\end{equation}
To obtain this inequality write the extra cost as
\[
 \frac{d_S}{4.741}(2C\beta'_G+4.741\beta'_S)
 +\Big(d_G-\frac{2C d_S}{4.741}\Big)\beta'_G .
\]
The first term is at least $d_S R/4.741$ and the second is nonnegative.
The following are strict lower endpoints, each with an upper endpoint obtained by adding $10^{-12}$. The two integer vectors $Y_2,Y_6$ and the ten integers $10^{14}\xi$ are given under \texttt{witness} in \texttt{conditional.json}.
\begin{center}
\begin{tabular}{lr@{\hspace{9mm}}lr}
\toprule
Quantity & Lower endpoint & Quantity & Lower endpoint\\
\midrule
$R$ & $0.003179624255$ & $d_G$ & $0.223183969721$\\
$C$ & $6.943191504424$ & $d_S$ & $0.047564361981$\\
$U_0(y)$ & $0.563845796795$ & $U_0(y)+d_S R/4.741$ & $0.563877696563$\\
\bottomrule
\end{tabular}
\end{center}
In particular $4.741d_G>2C d_S>0$. This single choice of $\xi,\zeta$ proves the assertion for all the multipliers and distributions in \eqref{replacement}.
\end{proof}

For the actual multipliers $(\beta_G,\beta_S)=10^{-12}(267519,653329423)$, the obstruction can be read off already at the transverse degrees. The table gives
\[
 \frac{R-2C\beta_G}{\beta_S}>4.861,
\]
whereas every distribution in \eqref{necessary} gives at most $4.741$. The endpoint calculation explains why increasing the multipliers to compensate for this deficit is too costly.

No realisability of these free moments by signs is required. The proposition concerns the supremum taken in completing squares. It leaves open what can be achieved by changing the two weights, combining their integrands before taking the inverse Gram matrix, or reoptimising the other inequalities. In particular it gives no upper bound for $\KG$.

\subsection{A limitation for this game}
For comparison, let $B(q)$ be the supremum of \eqref{energy} over all dimensions and odd signs for the game of Theorem~\ref{main}. Taking $f=g=\sg(S)$ gives
\[
 B(q)\ge\frac{2}{\pi}\sum_{l=0}^{10}\frac{\binom{2l}l}{4^l(2l+1)}\,q_{2l+1}.
\]
Indeed $\E[\sg(S)\psi_{2l+1}(S)]=\sigma\He_{2l}(0)/\sqrt{(2l+1)!}$ by integration by parts. Substitution of our eleven numerators gives
\[
 1.77343656643021<1/B(q)<1.77362764675950 .
\]
The right endpoint limits the improvement obtainable by sharpening the estimate of the sign norm of this particular multiplier. Changing the game may change that limit.

\subsection{A test for an upper-bound construction}
Let $c$ be in the closed convex hull in $\ell^1$ of the sequences $c_m=\langle\Pi_m f,\Pi_m g\rangle$ arising from odd signs. Put $A(c)=c_1-\sum_{m\ge3}|c_m|$. Then
\begin{equation}\label{upper}
 A(c)\le1/\KG,\qquad
 b-A(c)\ge 0.331678144475\sum_{m\ge3}|c_m|
\end{equation}
with $b$ as in the proof of Theorem~\ref{main}.

For the first inequality let $M=(m_{ij})$ be nonzero and choose unit vectors $u_i,v_j$ attaining its vector optimum $V(M)$. If $t_{ij}=\langle u_i,v_j\rangle$, then $d_m=V(M)^{-1}\sum_{ij}m_{ij}t_{ij}^m$ satisfies $d_1=1$ and $|d_m|\le1$ by taking tensor powers. The Gaussian rotation identity gives $\sum_m d_m c_m\le S(M)/V(M)$, where $S(M)$ is the sign optimum. Indeed, for a single pair of signs one may evaluate them on Gaussian vectors with cross-covariance $t_{ij}I$ simultaneously for all $i,j$, by applying a common standard Gaussian matrix to the vectors $u_i,v_j$. The general assertion follows by convexity and continuity. Since $A(c)\le\sum_m d_m c_m$, taking the infimum over $M$ proves the first inequality.

For the second inequality use $\sum_m q_m c_m\le b$, which follows for each pair of signs from the proof of Theorem~\ref{main} and extends to the closed convex hull. Since $q_1=1$ and the even terms vanish,
\[
 b-A(c)\ge\sum_{m\ge3}(|c_m|+q_mc_m)
 \ge\big(1-\sup_{m\ge3}|q_m|\big)\sum_{m\ge3}|c_m|.
\]
Now $\max_{m\ge3}|q_m|=0.668321855525$. For instance, exhibiting such a $c$ with $A(c)\ge1/1.774$ would require
\[
 \sum_{m\ge3}|c_m|\le\frac{b-1/1.774}{0.331678144475}<0.000540 .
\]
The absolute values are taken \emph{after} mixing the pairs of signs. Thus cancellation between different pairs is available.

\section{Verification of the numerical assertions}\label{verification}

The programs \texttt{verify\_exact.py} and \texttt{verify\_arb.py} use the same integer data and the same fifteen one-dimensional estimates. The latter are proved in Appendix~\ref{app}. The search for the game and multipliers used floating-point optimisation. No assertion concerning optimality or the accuracy of this search enters the proof.

\subsection{Representation of the data}\label{dataconv}
The common denominator is $10^{12}$ for \texttt{q}, \texttt{angles} and the fields \texttt{L,R,t,s,a,e,c,beta} in each interval record. The row weights \texttt{s} follow the increasing order of the indices. The rotation weights \texttt{a} start with the seven-point inequality. The entries in \texttt{e,c} specify the four parity weights and the heat multiplier. The entries of \texttt{beta} are $\beta_G,\beta_S$, in this order.

The field \texttt{poly} in \texttt{conditional.json} specifies an integer $z$ and a list of pairs $(H,D)$ defining a product $P$. For $h=10^{-9}H$, $d=10^{-9}D$ the factor is $u-h$ if $d=0$ and $(u-h)^2+d^2$ if $d>0$. The polynomial used is $\widetilde P=10^{-12}zP/c_0(P)$. In the notation of Section~\ref{cert} this means that $P_h=c(\widetilde P)$, $P_k=0$ and $s_N(P_h)=\mathcal N(\widetilde P)$ by \eqref{moment}. Its cost uses the absolute value of the scalar factor. In the files with joint supports two such pairs specify $P_+,P_-$ in this order. The integrals are evaluated by \eqref{integralpoly}.

\subsection{Integration and inversion}
Write $a_i=i/20$ for $0\le i\le240$, $a_{241}=\infty$, and denote the relative heights and cosines by $h_i,v_i$. Let $T_j(a)=\int_{|s|\ge a}s^{2j}\dd\gamma(s)$ and $\Delta_iT_j=T_j(a_i)-T_j(a_{i+1})$, with $T_j(\infty)=0$. Then
\begin{equation}\label{moments}
 \int_{\R}\frac{s^{2j}}{w(s)\rho_r(v(s))}\dd\gamma(s)
 =\Big(\sum_i h_i\Delta_iT_0\Big)\sum_i\frac{\Delta_iT_j}{h_i\rho_r(v_i)}.
\end{equation}
Thus the final bin includes the entire unbounded tail. The integer calculation uses $0\le j\le21$ and the identities
\[
 T_0(a)=1-\sigma a\int_0^1e^{-a^2t^2/2}\dd t,\qquad
 T_j(a)=(2j-1)T_{j-1}(a)+\sigma a^{2j-1}e^{-a^2/2}\quad(j\ge1).
\]
The integrated error on expanding the exponential in the first formula through power $549$ of $a^2t^2/2$ is at most $(a^2/2)^{550}/(550!\,1101)$ before multiplication by $\sigma a$, by Taylor's theorem. For $w_G$ the moments of $\dd\gamma/w_G$ start at $(1-\theta^2)^{-1/2}$ and are multiplied successively by $(2j-1)/(1+\theta)$. The program forms products of the Hermite polynomials in the monomial basis and inverts by bordering, checking positivity of each new Schur pivot.
For the recurrence, write $s^{2j}=s^{2j-1}s$ and integrate $s e^{-s^2/2}$ on $[a,\infty)$. The boundary term gives the last term of $T_j$ and differentiation of $s^{2j-1}$ gives the first. For the inversion, suppose the previously treated block is $A$ and put $z=A^{-1}b$, $\delta=d-b^\top z$. At the next step we use
\[
 \begin{pmatrix}A&b\\b^\top&d\end{pmatrix}^{-1}
 =\begin{pmatrix}A^{-1}&0\\0&0\end{pmatrix}
 +\delta^{-1}\binom{z}{-1}\binom{z}{-1}^{\!\top}.
\]
A positive lower endpoint for $\delta$ both permits the division and certifies positive definiteness of the enlarged block.

The other calculation uses Arb at $384$ bits. It computes $G_p^\circ$ by \eqref{gaussD}. For the step functions it integrates Hermite polynomials directly, using the product formula and
\[
 \int_{|s|\ge a}\He_{2j}(s)\dd\gamma(s)=\sigma e^{-a^2/2}\He_{2j-1}(a)\quad(j\ge1).
\]
The zeroth integral is the complementary error function at $a/\sqrt2$. It inverts the resulting Gram matrices by ball arithmetic. For the exchange average in Section~\ref{comparisons} both programs use the mesh $1/5$ and the constant cosine $37/40$.
The product formula used here is
\[
 \He_m(s)\He_n(s)=\sum_{i=0}^{\min(m,n)}
 i!\binom mi\binom ni\He_{m+n-2i}(s).
\]
Indeed the product of the generating functions with parameters $u,v$ is $e^{uv}$ times the generating function with parameter $u+v$. Comparing coefficients gives the formula. Thus for indices of equal parity only the even integrals displayed above are needed.

\subsection{Endpoint enclosures}\label{endcheck}
Put $b_0=0.5639$, $d=a\omega-\ell$ and $d_0=b_0-W(x)-(2\alpha-t_0)a+ma^2$. The endpoint matrix is
\[
 V=\begin{pmatrix} H&d\\d^\top&d_0\end{pmatrix},
 \qquad b_0-U(x)=\min_\xi(\xi,1)^\top V(\xi,1)=\frac{\det V}{\det H}.
\]
The integer calculation uses intervals in units of $10^{-164}$. To test a matrix it rounds outwards on a grid of mesh $10^{-32}$ and subtracts from each diagonal entry of the lower endpoint matrix the sum of the widths in that row. This gives a lower bound in the ordering of symmetric matrices by diagonal dominance. After a further subtraction of $10^{-13}I$, positive definiteness is checked by fraction-free elimination. For the determinant ratio we use the lower matrix and the corresponding upper matrix \emph{without} the additional shift. The minimum formula gives monotonicity in $V$. This step supplies the enclosure for $U(x)$ at the stated precision, even though $b_0$ exceeds the target $b$.
Here are the details of the enclosure. Let $A$ be the symmetric matrix of entrywise lower endpoints, let $\Delta$ be the matrix of widths, and put $D_{ii}=\sum_j\Delta_{ij}$ with $D$ diagonal. For any enclosed symmetric matrix $V$ and real vector $z$,
\[
 |z^\top(V-A)z|\le\sum_{i,j}\Delta_{ij}|z_iz_j|
 \le\tfrac12\sum_{i,j}\Delta_{ij}(z_i^2+z_j^2)=z^\top Dz .
\]
Thus $A-D\preceq V\preceq A+D$. Write $s(B)$ for the last Schur complement of a positive definite matrix $B$. Completing the square gives $s(V)=d_0-d^\top H^{-1}d$ and shows that $s(V)$ is the infimum over vectors with last coordinate one. Taking these infima preserves both inequalities, so
\[
 b_0-s(A+D)\le U(x)\le b_0-s(A-D).
\]
This explains the reversal of the two bounds when passing from pivots to endpoint values. If an integer matrix is obtained by multiplying $B$ by $10^{32}$, the ratio of its last two leading principal minors must be divided by $10^{32}$ to recover $s(B)$.

The Arb calculation tests positivity by elimination and evaluates \eqref{usym} by direct inversion. For Proposition~\ref{frozen} the integer calculation recovers $U_0(y)$ by subtracting $d_G\beta_G+d_S\beta_S$ from $b_0-(\xi,1)^\top V(\xi,1)$. The Arb calculation evaluates the original quadratic before adding either weight. Both calculations give the displayed enclosures. The additional quotient $R/\beta_S$ in the numerical output is about $4.866801$. Subtracting $2C\beta_G/\beta_S$ gives the quotient in Section~\ref{obstruction}, which lies between $4.861114$ and $4.861115$.

\subsection{Scalar functions and comparison calculations}
The first line of the table in Section~\ref{comparisons} uses \texttt{joint.json}. The next four lines use \texttt{fixed.json}, \texttt{gaussian.json}, \texttt{separate.json} and \texttt{weighted.json}, respectively. The sixth line uses \texttt{weighted.json} a second time with the modification of Theorem~\ref{exchange}. The last line uses \texttt{conditional.json}. All the estimates use the same one-dimensional bounds.

In the calculation of the first line of the table in Section~\ref{comparisons} the integer intervals use denominator $10^{64}$ in \texttt{exact\_game.py}. The Hermite polynomials are computed by the recurrence $s\,\He_j=\He_{j+1}+j\,\He_{j-1}$. The two cosines in the seven-point test are isolated by bisection in $(1/2,1)$ and $(0,1/2)$ for $8z^3-4z^2-4z+1$. Square roots use integer square roots. The power series for the exponential, the error function and the logarithm are enclosed with explicit remainder bounds.

For clarity we give the error estimates used in computing the entries. All interval operations, including divisions, are rounded outwards on the indicated decimal grid. The value of $\pi$ is obtained from $16\arctan(1/5)-4\arctan(1/239)$, bounding the error after $60$ terms in each series by the next term. For $z=(1-t)/(1+t)$ the expansion of $-\log t$ after $400$ terms has remainder between zero and $2z^{801}/(801(1-z^2))$. For $0\le x\le1024$ we evaluate $e^{-x/1024}$ through degree $53$, with error at most $(x/1024)^{54}/54!$, and square ten times. Finally, writing $y=-\log t$, we use
\[
 p_\lambda(t)=2\sqrt{y/\pi}\int_0^1 e^{-(1+\lambda)yv^2}\dd v.
\]
Taylor's formula with integral remainder, or the Lagrange bound on the positive half-line, bounds the error in the integral after terms $0,\ldots,87$ by $((1+\lambda)y)^{88}/(88!\cdot177)$. The range restrictions on the arguments are checked before evaluation. In particular this procedure need not locate the zeros of any polynomial numerically.
For example, the logarithm bound follows by writing $-\log t=2\int_0^z(1-u^2)^{-1}\dd u$. The unintegrated remainder of the geometric sum is $u^{800}/(1-u^2)$, bounded above by $u^{800}/(1-z^2)$. Likewise the factor $177$ in the exponential remainder comes from integrating $v^{176}$ over $[0,1]$.

For the matrix check in this calculation we use the same diagonal enclosures as in Section~\ref{endcheck}, again with mesh $10^{-32}$. For \eqref{endpoint} we first move the constant coordinate to the last position, applying the same permutation to the rows and columns. With $b_0=0.5638939045$ the last Schur complement now equals $b_0$ minus \eqref{schur}. Bounding this complement by the corresponding ratios of consecutive leading principal minors gives \eqref{numb}.

The programs \texttt{verify.py} and \texttt{recheck.py} give two further checks using Arb arithmetic. The former evaluates \eqref{schur} with interval inverses at $256$ bits. The latter computes the projections from Gaussian moments at $420$ bits and checks the leading principal minors of \eqref{endpoint} at $b_0$. Both the latter calculation and the integer interval calculation verify positivity of the $1638$ transverse and $78$ endpoint matrices after subtraction of $10^{-11}I$ at this auxiliary value $b_0$. The sharper value in \eqref{numb} comes from the Schur complements themselves.

\appendix
\section{Proof of Lemma~\ref{rows}}\label{app}

For clarity we separate the one-dimensional calculation into the discretisation, the interpolation error, and the proof of the resulting integer inequalities. The input consists of rational matrices and vectors and a symmetric list of $36$ positive subdivision counts per row. Only the numerical entries needed from the table in \cite{HJM} are reproduced in \texttt{lower\_rows.json}. All the estimates below refer to a single row before multiplication by $s_i$.
\subsection{The discretisation}
Fix \(Y\) and use the unscaled data of row \(i\).
Let \(m\) concatenate the moments of \(f=h+k\) and \(g=h-k\)
against \(\psi=(\psi_0,\dots,\psi_{21})^\top\) in \(S\).
Assemble \(L_h,L_k\) from the respective parity blocks of \(H,K\) and
extend \(\ell_h,\ell_k\) by zeros in the even positions.
The form $F_i$, expressed in terms of these moments, is \(F(m)=m^\top Rm+\ell^\top m\),
where \(e_1\) denotes the coordinate of degree one and
\[
 R=\tfrac14\begin{pmatrix}L_h+L_k&L_h-L_k\\L_h-L_k&L_h+L_k\end{pmatrix},
 \qquad
 \ell=\binom{t_0e_1/2-\ell_h-\ell_k}{t_0e_1/2-\ell_h+\ell_k}.
\]
We use the discretisation of Heilman, Jones and Malavolta \cite[Appendix~B.2]{HJM}.
Each successive half-unit interval in \([-9,9]\) is divided into as many
equal parts as specified by \texttt{counts}. On a part \([a,b]\), write
\(u=(S-a)/(b-a)\). In the basis \((1-u)^2,2u(1-u),u^2\) the quadratic
interpolant \(I\psi\) at the endpoints and midpoint has coefficients
\(\psi(a),2\psi((a+b)/2)-(\psi(a)+\psi(b))/2,\psi(b)\).
Multiply each column by the Gaussian integral of its basis function on the part,
adding the two columns at each shared endpoint. Denote the resulting matrix by
\(V\), and set \(B_*=\operatorname{diag}(V,V)\).

Put \(\zeta=2Rm+\ell\), \(P_d=\zeta_d^\top\psi\) for the blocks \(d=f,g\),
and \(\varepsilon=\operatorname{sgn}(B_*^\top\zeta)\), with either sign at zero.
Since \(R\succ0\) and the basis functions are nonnegative,
\[
 F(m)-F(B_*\varepsilon)\le\zeta^\top m-\|B_*^\top\zeta\|_1
 \le \sum_{d=f,g}\int_{-9}^9 |P_d-IP_d|\dd\gamma_1+T_i.
\]
For the first inequality expand $F$ at $m$. The remainder at $B_*\varepsilon$ is $(B_*\varepsilon-m)^\top R(B_*\varepsilon-m)\ge0$, and $\zeta^\top B_*\varepsilon=\|B_*^\top\zeta\|_1$. For the second, $\zeta^\top m=\sum_d\int P_d(s)d(s,Y)\,\dd\gamma_1(s)\le\sum_d\int|P_d|\,\dd\gamma_1$. On a panel write $IP_d=\sum_j c_j B_j$ in the indicated basis. Nonnegativity gives $\int |IP_d|\,\dd\gamma_1\le\sum_j|c_j|\int B_j\,\dd\gamma_1$. Summing gives $\|B_*^\top\zeta\|_1\ge\sum_d\int_{-9}^9|IP_d|\dd\gamma_1$.
At a shared endpoint the two columns are positive multiples of the same evaluation vector, so merging them preserves the sum of absolute values. For the exterior term, \(\|m\|_2\le\sqrt2\) by Bessel's inequality, so we take
\[
 T_i=\sum_{d=f,g}\sum_{j=0}^{21}
 \bigl(|\ell_{d,j}|+2\sqrt2\,\|R_{(d,j),\,\cdot}\|_2\bigr)
 \int_{|S|>9}|\psi_j(S)|\dd\gamma_1.
\]
For $j=0$ the last integral is $2\gamma_1((9,\infty))$. It equals \(2\phi(9)\psi_{j-1}(9)/\sqrt j\) for \(j>0\),
where \(\phi\) is the standard normal density. Indeed, for \(s\ge9\)
the Hermite recurrence gives \(\mathrm{He}_j(s)/\mathrm{He}_{j-1}(s)\ge s/2\)
by induction, since \(4(j-1)\le81\). Now use parity and integrate
\((\phi\psi_{j-1})'=-\sqrt j\,\phi\psi_j\).

Round \(B_*\) to the nearest multiples of \(2^{-42}\) and \(R,\ell\)
to those of \(2^{-40}\), denoting the results by bars.
With entrywise absolute values put
\(b=|\bar B_*|\mathbf1,\ \delta=|B_*-\bar B_*|\mathbf1,\ w=b+\delta\).
By expansion the error in \(F(B_*\varepsilon)\) is at most
\[
 E_i^{\rm in}=\delta^\top|\bar R|(2b+\delta)+w^\top|R-\bar R|w
       +|\bar\ell|^\top\delta+|\ell-\bar\ell|^\top w.
\]
Indeed, put $u=B_*\varepsilon$, $\bar u=\bar B_*\varepsilon$. Then $|u|\le w$, $|\bar u|\le b$, $|u-\bar u|\le\delta$, coordinatewise, and
\[
 u^\top Ru-\bar u^\top\bar R\bar u
 =u^\top(R-\bar R)u+(u-\bar u)^\top\bar R(u+\bar u).
\]
For the linear term use $(\ell-\bar\ell)^\top u+\bar\ell^\top(u-\bar u)$. Each of the four resulting bounds is uniform in the choice of signs.
Multiply the rounded form by \(2^{44}\), collect like monomials using
\(\varepsilon_j^2=1\), and round each coefficient to the nearest integer,
including the constant only once. This defines the integer polynomial \(P_i\).
Let \(E_i^{\rm gr}\) be the sum of absolute coefficient errors divided by
\(2^{44}\). Thus, given \(P_i\le\mathcal I_i\) on the sign cube and writing
\(\mathcal E(Y)\) for the sum of the interior integrals, we obtain
\[
 \mathbb E_Y F(m)\le 2^{-44}\mathcal I_i+E_i^{\rm in}+E_i^{\rm gr}
                +T_i+\mathbb E_Y\mathcal E(Y).
\]

\subsection{Estimating the interpolation error}

To estimate $\mathcal E(Y)$ it is convenient to return to the moments of $h$ and $k$. With $L_h,L_k,\ell_h,\ell_k$ as above put
\[
 b_h=\tfrac12 t_0 e_1-\ell_h,\qquad b_k=-\ell_k,\qquad
 m_c=\int_{\mathbb R}\psi(t)c(t,Y)\dd\gamma_1(t)\quad(c=h,k).
\]
The fibre form is
$\sum_{c=h,k}(m_c^\top L_c m_c+2b_c^\top m_c)$.
In the rest of this subsection the subscript $c$ ranges over $h,k$. Writing $P_c(s)=\psi(s)^\top(L_c m_c+b_c)$, the two gradient polynomials in the original sign variables $f,g$ are $P_h+P_k$ and $P_h-P_k$. Indeed, varying the moments of $f$ varies each of $m_h,m_k$ by half that amount, and varying those of $g$ gives the same increments with a minus sign for $m_k$.

Let $I$ denote quadratic interpolation at the two endpoints and the midpoint of each panel, and set $R_c=P_c-IP_c$. The sum of the two interior integrals above is
\[
 \mathcal E(Y)=2\int_{-9}^{9}\max\{|R_h(s)|,|R_k(s)|\}\dd\gamma_1(s).
\]
Here we used $|u+v|+|u-v|=2\max\{|u|,|v|\}$. 

On a half-unit interval $J=[a,a+1/2]$ expand the vector polynomial $\psi'''$ in the Bernstein basis $B_j^n(u)=\binom nj u^j(1-u)^{n-j}$,
\[
 \psi'''(s)=\sum_{j=0}^{18}v_{Jj} B_j^{18}(2(s-a)).
\]
Choose any polynomial $G_{Jj}$ whose third derivative is $B_j^{18}(2(s-a))$ and let
\[
 \omega_{Jj}=\int_J |G_{Jj}-IG_{Jj}|\dd\gamma_1.
\]
For a panel $[a',b']$ with midpoint $m$ the interpolation remainder at any noninterpolation point $s$ is
\[
 (G_{Jj}-IG_{Jj})(s)=\tfrac16 G_{Jj}'''(\xi)(s-a')(s-m)(s-b')
 \quad\text{for some }\xi\in(a',b').
\]
The sign is therefore determined on each half of the panel. Adding a quadratic to $G_{Jj}$ has no effect on the remainder.
These weights do not depend on the constants of integration. Moreover, on each panel with midpoint $m$, $(m-s)(G_{Jj}-IG_{Jj})(s)\ge0$ since $G_{Jj}'''\ge0$. Thus the weights can be calculated by integrating polynomials separately on the two halves of each panel. Since interpolation is exact on quadratics, we have $\psi-I\psi=\sum_j v_{Jj}(G_{Jj}-IG_{Jj})$ on $J$. Suppressing the double index $J,j$ in favour of $\nu$, we obtain
\[
 \mathcal E(Y)\le 2\sum_\nu \omega_\nu\max_{c=h,k}
 |v_\nu^\top(L_c m_c+b_c)|.
\]
We shall use the nonnegative functions
\[
 A(t)=2\sum_\nu\omega_\nu |v_\nu^\top L_h\psi(t)|,\qquad
 B(t)=2\sum_\nu\omega_\nu\max_{c=h,k}|v_\nu^\top L_c\psi(t)|.
\]
Write $D(u)=2\sum_\nu\omega_\nu\max\{|v_\nu^\top(L_h u+b_h)|,|v_\nu^\top b_k|\}$. By the triangle inequality and $|h|+|k|=1$ we have $\mathcal E(Y)\le D(0)+\int B\dd\gamma_1$.

A further gain is possible when $x$ is close to one. Put $u_*=\int\psi(t)\operatorname{sgn}(t)\dd\gamma_1(t)$ and subtract $\operatorname{sgn}(t)$ from $h(t,Y)$ in the integral defining $m_h$. The constant term is now bounded by $D(u_*)$. For $t\ne0$, the three possibilities for $h(t,Y)$ give the following bounds for the remaining integrand.
\[
\begin{array}{c|ccc}
 h(t,Y)&\operatorname{sgn}(t)&0&-\operatorname{sgn}(t)\\ \hline
 1-\operatorname{sgn}(t)h(t,Y)&0&1&2\\
 \text{upper bound}&0&B(t)&2A(t)
\end{array}
\]
Since $\mathbb E[|S|-Sh(S,Y)]=\sigma(1-x)$, for any $\rho\ge0$ this gives
\[
 \mathbb E\mathcal E(Y)
 \le D(u_*)+\rho\sigma(1-x)+
 \int_{\mathbb R}\max\{0,B(t)-\rho |t|,2A(t)-2\rho |t|\}\dd\gamma_1(t).
\]
Indeed, subtracting $\rho|t|(1-\sg(t)h(t,Y))$ from the bottom line of the table gives precisely the three quantities under the maximum. The integral of the subtracted term, averaged in $Y$, is $\rho(\sigma-a)$. Only this last estimate requires averaging over $Y$.

For completeness we specify how the last integrals are bounded. On each half-unit block of $[-9,9]$ we express $\psi(t)$ and $|t|$ in the Bernstein basis of degree $21$. Evaluating the convex integrands on the individual control vectors and integrating the basis functions gives an upper bound by Jensen's inequality. On $|t|>9$ the contribution to $\int B\dd\gamma_1$ is at most
\[
 T_0=2\sqrt{\gamma_1(\{|t|>9\})}\sum_\nu\omega_\nu
 \big(\|L_h^\top v_\nu\|^2+\|L_k^\top v_\nu\|^2\big)^{1/2}
\]
by orthonormality and Cauchy--Schwarz. The corresponding contribution in the last maximum is bounded by $2T_0$.
In more detail, for a control vector $z_j$ consisting of the Bernstein coefficients of $(\psi,|t|)$ and a convex integrand $\Phi$, the pointwise bound on a block is
\[
 \Phi\Big(\sum_j B_j^{21}(u)z_j\Big)\le\sum_j B_j^{21}(u)\Phi(z_j),
\]
since the basis functions are nonnegative and sum to one. In the exterior estimate use $\max\{|a|,|b|\}\le(a^2+b^2)^{1/2}$ before applying Cauchy--Schwarz on the tail set. Orthonormality gives $\int|v_\nu^\top L_c\psi|^2\,\dd\gamma_1=\|L_c^\top v_\nu\|^2$. Finally $A\le B$ bounds the last maximum by $2B$.

The implementation in \texttt{check\_interior.py} uses only positive half-unit blocks for $s$. Indeed, the panel counts are symmetric and $\psi(-s)=J_*\psi(s)$ with $J_*=\operatorname{diag}((-1)^j)$. Reflection sends $v_{Jj}$ to $-J_*v_{Jj}$ with the Bernstein order reversed, preserving the corresponding $\omega_{Jj}$. Both matrices commute with $J_*$, whereas $b_c$ and $u_*$ are supported on the odd coordinates. Thus the negative half contributes equally in $D$ and $T_0$, and its contribution to $A(t),B(t)$ is obtained by replacing $t$ by $-t$. In particular both functions are even.

For the Gaussian polynomial integrals the implementation uses $u=2(s-a)$ and $M_j=\int_l^r u^j\dd\gamma_1(s)$. Integration by parts gives
\[
 M_{j+1}=2\big(u(l)^j\phi(l)-u(r)^j\phi(r)\big)-2aM_j+4jM_{j-1},
\]
with $\phi$ the standard Gaussian density and the last term omitted at $j=0$. The coordinates of $u_*$ are zero in degree zero and $\sigma$ in degree one, and satisfy $(u_*)_j=-(j-2)(u_*)_{j-2}/\sqrt{j(j-1)}$ for $j\ge2$ by the Hermite recurrence. This implementation uses Arb at $360$ bits. The second implementation in \texttt{alt\_interior.py} uses all $36$ blocks and Arb at $320$ bits. Each row $(i,U_i,L,d_i,e_i')$ means that the unscaled interior error, averaged over $Y$, is at most $10^{-12}\min\{U_i,d_i+e_i'(1-x)\}$, with $\rho=10^{-6}L$.

\subsection{Verification of the integer inequalities}
We give details of the independent check of the integer bounds of Heilman,
Jones and Malavolta and the refinements of Uyar. The supplied data specify
choices of subdivisions, multipliers and branching variables. All coefficients
and upper bounds are recomputed. 

Write the current polynomial as
\(c+\sum_j a_j\varepsilon_j+\sum_{j<k}a_{jk}\varepsilon_j\varepsilon_k\).
Use vertices \(j^+,j^-\) and two terminals labelled \(+,-\).
Join \(j^+\) to the terminal of sign \(a_j\) and \(j^-\) to the other,
with capacity \(|a_j|\). For \(a_{jk}>0\) join the two pairs of like copies,
and for \(a_{jk}<0\) the unlike copies, with capacity \(|a_{jk}|\).
Omit zero capacities. A cut assigning \(\varepsilon_j,-\varepsilon_j\)
to the two copies has capacity equal to
\(c+\sum_j|a_j|+\sum_{j<k}|a_{jk}|\) minus the polynomial.
Hence subtracting an unrestricted minimum cut gives an upper bound.
The verifier checks a flow of the same value against the original capacities,
including conservation at every nonterminal.
For example, a pair with coefficient $a_{jk}$ contributes zero to a consistent cut if $\varepsilon_j\varepsilon_k=\sg a_{jk}$, and $2|a_{jk}|$ otherwise. Both values are $|a_{jk}|-a_{jk}\varepsilon_j\varepsilon_k$. The linear term gives $|a_j|-a_j\varepsilon_j$ by the same argument with a terminal. Every feasible flow has value at most the capacity of any cut, by summing conservation over the source side. Thus equality of the two computed integers certifies minimality.

For such a minimum cut \(x\), all pairs receiving opposite signs may be fixed
simultaneously. Indeed, interchanging each pair and reversing the nonterminal signs
gives another minimum cut \(x'\), with the terminal labels unchanged.
Sort \(x,x'\) and any consistent cut \(z\) coordinatewise. This cannot increase
the sum of capacities, since at each edge the number of disagreements after
sorting is the absolute difference between the two counts of positive signs.
The two extreme cuts each cost at least the minimum, so the median costs at
most as much as \(z\). It is consistent and agrees with \(x\) on the indicated
pairs. Thus some maximiser respects the fixings. If necessary we substitute
them, split on a free sign and prove both branches.
To check the assertion about the median, consider a single pair. If its two labels in $x$ are opposite, then $x'$ agrees there with $x$, so both labels persist. If the labels coincide, $x'$ reverses both and the median takes the two labels of $z$. In either case the median is consistent. Starting with an optimal consistent $z$ therefore preserves optimality.

Before these steps we check invariance of \(P_i\) under grid reflection
combined with negation, so the first sign at zero may be fixed to \(+1\).
Except in row \(34\) we also subdivide \([-1,1]^2\) by successive cuts
into two closed rectangles, using coordinates
\(u_k=v_k^\top\varepsilon/\|v_k\|_1\) for two nonzero integer vectors.
On \(\prod_k[l_k,h_k]\) add to \(P_i\) the nonnegative expression
\[
 2^{24}\sum_{k=1}^2 p_k(u_k-l_k)(h_k-u_k),\qquad p_k\in\mathbb Z_{\ge0}.
\]
For one coordinate write $v=v_k$, $D=\|v\|_1$, $l=l_k$, $h=h_k$. Before multiplication by $2^{24}p_k$ the added polynomial is
\[
 -lh-\frac{\sum_j v_j^2}{D^2}
 +\frac{l+h}{D}\sum_jv_j\varepsilon_j
 -\frac{2}{D^2}\sum_{j<j'}v_jv_{j'}\varepsilon_j\varepsilon_{j'} .
\]
This identifies the two contributions to the constant and shows why a coefficient error of half a unit costs at most half a unit on the entire sign cube.
After collecting the squares, round each contribution to the nearest
integer, treating the two constant terms separately for each \(k\).
Charge half a unit per nonintegral contribution, rounding each coordinate's
total charge upwards. We bound the rounded polynomial over all signs with
the initial fixing, then add these charges. Alternatively we discard a box
if the minimum of a linear functional there exceeds its maximum over all
signs with the fixing. To spell this out, suppose that sign $j_0$ was fixed at $+1$. If $\alpha_1,\alpha_2$ are integers and $w=\alpha_1v_1+\alpha_2v_2$, then
\[
 \sum_{k=1}^2 \|v_k\|_1\min\{\alpha_k l_k,\alpha_k h_k\}
 \le w^\top\varepsilon\le w_{j_0}+\sum_{j\ne j_0}|w_j|.
\]
Thus a strict reversal of the inequality between the outer terms certifies that the rectangle contains no admissible sign vector.

\subsection{The numerical bounds}
The six integer bounds for $i\le6$ in the selected rows are those in \cite{HJM}. For the remaining nine rows we use the improved bounds of \cite{Uyar}. The proof just described uses the subdivision and branching choices from those sources. The verifier regenerates the graphs and checks every bound. In all, $335$ terminal rectangles require a calculation, two more are excluded by linear inequalities, and $810$ flows are checked, including the direct calculation for row $34$.

The table gives the integer upper bounds $\mathcal I_i$ and the costs in Lemma~\ref{rows}. In particular $b_i$ is the ceiling of $10^{15}(2^{-44}\mathcal I_i+E_i^{\rm in}+E_i^{\rm gr}+T_i)$. The last three columns are rounded upwards in units of $10^{-12}$. Combining the estimates of the preceding three subsections proves Lemma~\ref{rows}.

\begin{center}
\small
\begin{tabular}{rrrrrr}
\toprule
$i$&$\mathcal I_i$&$b_i$&$U_i$&$d_i$&$e_i'$\\
\midrule
0 & 473426329538 & 26911171487060 & 172474983 & 122601853 & 79788457\\
1 & 5724345470157 & 325391367922736 & 76318924 & 23385214 & 79788457\\
2 & 11938992126601 & 678653136850965 & 1841052 & 541792 & 3191539\\
3 & 14849669359325 & 844105978180599 & 10966763 & 3388952 & 15957692\\
4 & 15658098888292 & 890059879388275 & 6656560 & 1320529 & 15957692\\
6 & 16132183661364 & 917008480713041 & 5629806 & 1220315 & 12766153\\
12 & 16904270904928 & 960896564872116 & 2924379 & 615803 & 7978846\\
15 & 17139668754781 & 974277385382591 & 2455107 & 526809 & 7978846\\
19 & 17371626297441 & 987462647165853 & 1829104 & 299587 & 7978846\\
20 & 17424026916668 & 990441277665726 & 1848069 & 316415 & 7978846\\
23 & 17565299622850 & 998471703235407 & 1633008 & 250064 & 7978846\\
26 & 17706756227993 & 1006512580962839 & 1601061 & 226292 & 7978846\\
30 & 17901679358754 & 1017592677109176 & 1776409 & 176358 & 11170384\\
32 & 17987383586474 & 1022464396593013 & 1951958 & 178999 & 12766153\\
34 & 18150342869679 & 1031727559903931 & 1702394 & 123548 & 23936537\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Integer arithmetic and reproduction}
We give a few details to make the conventions in the integer calculation unambiguous. Write $V_0=2^{42}\bar V$ and let $D_0,J_0$ be the upper left and upper right blocks of $2^{40}\bar R$. Put
\[
 A_0=V_0^\top D_0V_0,\qquad B_0=V_0^\top J_0V_0.
\]
Before rounding, the constant in $P_i$ is $2^{-79}\operatorname{tr}(A_0)$. A pair of distinct signs in the same block has coefficient $2^{-79}(A_0)_{jk}$ and a pair in different blocks has coefficient $2^{-79}(B_0)_{jk}$, also when $j=k$ in the latter case. Indeed $40+2\cdot42-44-1=79$, where the final subtraction accounts for the two equal contributions. For the linear coefficients the divisor is $2^{38}$, since $40+42-44=38$. All these roundings are checked to be unambiguous.

The initial coefficients are calculated with arbitrary precision integers. Before the graph computations, and again after the rectangle corrections, the program checks that the sum of absolute coefficients, counting pair coefficients twice and including the constant, is less than $2^{60}$. Substituting signs cannot increase this sum. The two residual capacities of an undirected edge add up to twice its original capacity. Thus the signed $64$-bit computations of the reduced coefficients and flows are within range. The products in the rectangle correction and the checks of flow conservation use signed $128$-bit integers. The source files give the bounds on the factors in these products.

In the directory \texttt{Grothendieck-lower} the program \texttt{integers.py} checks the bounds $\mathcal I_i$ using the two compiled routines. The program \texttt{check.py} recomputes both cost tables, compares every entry, and runs both Arb verifiers on the three data sets. A separate calculation uses \texttt{alt\_base.py} and \texttt{alt\_interior.py} to recompute the costs. The routines in \texttt{flows} build the integer problems anew and check the capacities, conservation of flow, cut values and branching decisions.

\subsection*{Computational material and disclosure}
The ancillary files contain the rational data, verification programs and instructions for reproducing the computation. The command \texttt{sh reproduce.sh} runs the verification of the Gaussian inequalities, the recalculation of the one-dimensional costs and the integer checks. The file \texttt{README.md} describes the individual programs and the comparison calculations. No optimisation software or downloaded numerical bound is needed. The work involved substantial use of OpenAI's ChatGPT and Codex in developing the arguments, drafting the text, constructing the numerical examples and writing and testing the verification programs. The separate implementations provide computational cross-checks. The proof has not been formally verified.

\end{document}